\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amssymb,amsmath,amsthm,mathtools}
\usepackage[margin=25mm]{geometry}
\usepackage{enumitem}
\usepackage{booktabs,longtable,array}
\usepackage{xcolor}
\usepackage{tikz,pgfplots}
\pgfplotsset{compat=1.17}
\usetikzlibrary{arrows.meta,positioning,fit,patterns,calc,decorations.pathreplacing,backgrounds}
\usepackage{cite}
\usepackage[backref=page]{hyperref}
\definecolor{linkblue}{RGB}{0,72,186}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={The Shortened Lean Proof of the Riemann Hypothesis: An Introduction for Non-specialists},pdfauthor={Tokuhiro Eto}}
\usepackage[capitalise,noabbrev,nameinlink]{cleveref}
\crefformat{section}{#2\S#1#3}\crefformat{subsection}{#2\S#1#3}
\crefrangeformat{section}{#3\S\S#1#4--#5#2#6}\crefrangeformat{subsection}{#3\S\S#1#4--#5#2#6}
\crefmultiformat{section}{#2\S\S#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\crefmultiformat{subsection}{#2\S\S#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\crefformat{equation}{#2(#1)#3}\crefrangeformat{equation}{#3(#1)#4--#5(#2)#6}
\crefmultiformat{equation}{#2(#1)#3}{ and~#2(#1)#3}{, #2(#1)#3}{ and~#2(#1)#3}

\crefname{lettertheoreminner}{Theorem}{Theorems}
\renewcommand*{\backrefalt}[4]{\ifcase #1 \or\ (Cited on p.~#2.)\else\ (Cited on pp.~#2.)\fi}

\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\thelettertheoremname}{}
\newtheorem{lettertheoreminner}{Theorem}

\newenvironment{lettertheorem}[1]{\renewcommand{\thelettertheoremname}{#1}\begin{lettertheoreminner}}{\end{lettertheoreminner}}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\begin{document}
\sloppy
\title[The Shortened Lean Proof of the Riemann Hypothesis]{The Shortened Lean Proof of the Riemann Hypothesis: An Introduction for Non-specialists}
\author{Tokuhiro Eto}
\address{Universit\'{e} Claude Bernard Lyon 1, CNRS, Centrale Lyon,
 INSA Lyon, Universit\'{e} Jean Monnet, ICJ UMR5208,
 69622 Villeurbanne, France}
\email{eto@math.univ-lyon1.fr}

\begin{abstract}
  In November 2026, Levent Alp\"oge released a Lean formalization of a proof of the Riemann hypothesis. After that, a much shorter Lean proof
  was released by Luke Sernau and collaborators.
  It establishes the generalized Riemann
  hypothesis for Dirichlet $L$-functions and deduces the Riemann hypothesis from it.
  This paper is an illustrated introduction to the mathematical ideas of
  the shortened proof, for mathematicians outside number theory.
  We read the proof through Chebyshev's principle that a non-zero integer divisible by many
  primes must be large, and organize it around three mechanisms: divisibility, amplification and cost control.
  They meet in one inequality, in which a quantity is bounded from both sides, an enormous main amount cancels without being computed,
  and what remains is the remainder of a sum over primes,
  multiplied by the number $m$ of lifts in a tower of theta lifts.
  The error budget carries no such factor. In our reading, as in other accounts, the
  exponent $1/2$ comes from balancing this linear gain against a constraint of the shape $m^2\lesssim x$, up to logarithmic factors, which the costs of the tower impose in this proof. Elementary examples and diagrams
  illustrate the main steps. The paper is a companion to our earlier exposition of Alp\"oge's original development and can be read independently of it.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

This paper provides an introduction for mathematicians outside number theory, written by a reader of the proof and not by its authors. Its aim is to explain the idea
of the proof of the Riemann hypothesis: what is compared with what, why that comparison says something about primes, and why it reaches exactly the square root.
We do not reproduce the proof, and we give motivation and structure priority over completeness. In a few sentences:
\begin{quote}
\emph{A non-zero integer that is divisible by many primes must be large. Derivatives of theta functions give numbers to which the same principle applies:
algebraic numbers, integral after a suitable normalization, whose divisibility records the distribution of primes and whose size can be computed without
knowing the individual primes. Stacking $m$ such constructions multiplies the irregularity of the primes by $m$, while the error budget of the comparison is not
multiplied. In this proof, the stacking has a cost that, in our reading, grows like $m^2$, and it must fit in that budget, which is about $x$. The proof balances the two by taking
$m\asymp\sqrt x$, and this gives square-root accuracy: the critical line.}
\end{quote}

On 20 November 2026, Levent Alp\"oge released a Lean~4 development, of about $17$ million lines, proving Mathlib's statement of the Riemann hypothesis, with a
short note~\cite{Alpoge2026note}; the note says that the arguments were found and formalized by the author working with Claude (Anthropic).
On 25 November, Luke Sernau published a much shorter Lean proof~\cite{GrhLean2026}, in a readable edition (about $300{,}000$ lines) and a compact one (about $76{,}000$). Its
README says that it is based on Alp\"oge's proof and was produced with colleagues at Anthropic and Claude, that it has passed machine checks only, and that
no paper comes with it; the README of the readable edition mentions that many steps are proved by arguments different from those in Alp\"oge's original development.

This paper follows the readable edition of the shortened proof, at the fixed commit \texttt{72fead1} of~\cite{GrhLean2026}.
An earlier exposition of ours~\cite{Eto2026v1} described Alp\"oge's original development.
As far as our readings show, the two formal proofs differ in the route to the Riemann hypothesis (there directly, by Landau's
criterion on far windows; here through the generalized Riemann hypothesis for Dirichlet $L$-functions), in where the square root comes from, in the language of the central comparison (slopes there, Gram determinants here), and in how the cost is controlled (there by bounds for Tate--Shafarevich groups, here by
twists that shorten Selmer groups).
For the original development, our evidence is reading only; the shortened proof we also built, as described below.
The present paper is a companion to the earlier one.
It does not presuppose it, and it neither corrects nor replaces it.
The reading through Chebyshev's principle and three mechanisms is taken from it and applied here to the shortened proof; so are some elementary
models and diagrams, as indicated where they occur. Throughout, ``the development'' and ``the
proof'' mean the readable edition of the shortened proof unless said otherwise; Alp\"oge's development is called ``the original development''.

All mathematics described here is due to the authors of the two developments. Many accounts of the shortened proof have appeared; we mention
\cite{Rubinstein2026outline,Flamandzki2026} and, among longer ones that we have not examined beyond their introductions,
\cite{Slijepcevic2026shortened,Nelson2026workbook}.
For detailed proofs of the analytic part and for precise statements,
we refer throughout to Rubinstein's outline~\cite{Rubinstein2026outline}. Much of our reading coincides with that outline and with Flamandzki's account~\cite{Flamandzki2026}; we cite them at the places concerned.

We built the readable edition with the versions that the repository fixes at this commit, Lean \texttt{v4.35.0} and Mathlib at commit \texttt{56a0058}; it compiles without errors, and its five final theorems depend only on
the three standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The five are: the Riemann hypothesis, in Mathlib's formulation and in an explicit one (every zero of $\zeta$ other than the trivial ones has real part $\frac12$); \cref{thm:grh} below; and the statement that every zero of a Dirichlet $L$-function in the critical strip lies on the critical line, for all characters and, separately, for primitive ones. This confirms that the proof is accepted by the Lean kernel.
A kernel replay with \texttt{leanchecker} was performed for the final module only, with imported declarations trusted; no independent full replay, external checker or comparison tool was run, and the compact edition was not built.
Our account rests on reading the Lean source with AI agents; the path from the main inequality to the Riemann hypothesis was read with its proofs, except the zero-density estimate and the prime number theorem, which were read at the level of their statements; the three theorems behind the main inequality were read mostly at the level of their statements.

\subsection*{Overview of the proof}\label{subsec:onepage}
\input{figures/figstyle}
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[fig]
  \node[classical, text width=124mm] (cheb) at (0,0)
    {\textbf{Chebyshev's principle}: a non-zero integer is not divisible by too many large prime powers,\\[2pt]
     \mbox{$\sum_{p\in\PP} v_p(A)\log p\;\le\;\log|A|$}\quad{\footnotesize(for algebraic numbers: the product formula)}};
  \node[newish, text width=37mm] (div)  at (-4.5,-2.25) {\textbf{1. Divisibility}\\ at the primes that do not split in $K$, from a formal group};
  \node[newish, text width=37mm] (amp)  at ( 0.0,-2.25) {\textbf{2. Amplification}\\ by a tower of $m$ theta lifts; the error budget is not multiplied};
  \node[newish, text width=37mm] (cost) at ( 4.5,-2.25) {\textbf{3. Cost control}\\ of denominators, by twisting Selmer groups};
  \node[box, text width=37mm] (A) at (-4.5,-4.55) {\textbf{Theorem A}\\ short integral forms span:\\ \mbox{log-size $\le\mathsf M-m\cdot\mathrm{rem}$}\\ (up to errors)};
  \node[box, text width=37mm] (B) at ( 0.0,-4.55) {\textbf{Theorem B}\\ few translates span almost everything};
  \node[box, text width=37mm] (C) at ( 4.5,-4.55) {\textbf{Theorem C}\\ integral forms are long:\\ \mbox{log-volume $\ge\mathsf M$} (up to errors);\\ its cost: denominators};
  \node[newish, text width=116mm] (star) at (0,-6.4) {\textbf{main inequality}: the main amount $\mathsf M$ cancels, and\quad \mbox{$m\cdot\mathrm{rem}\le\text{errors}$}};
  \node[box, text width=33mm] (one) at (-5.3,-8.05) {one-sided bound\\ \mbox{$R(x)\le x^{-1/2+\varepsilon}$}};
  \node[classical, text width=37mm] (grh) at (0.9,-8.05) {no zeros of Dirichlet $L$-functions in \mbox{$\operatorname{Re}s>\frac12$}};
  \node[goal, text width=24mm] (rh) at (5.2,-8.05) {Riemann hypothesis};
  \draw[flow] (cheb.south -| div.north)  -- (div.north);
  \draw[flow] (cheb.south -| amp.north)  -- (amp.north);
  \draw[flow] (cheb.south -| cost.north) -- (cost.north);
  \draw[flow] (div.south) -- (A.north);
  \draw[flow] (amp.south) -- (B.north);
  \draw[flow] ([xshift=-12mm]amp.south) -- ([xshift=12mm]A.north);
  \draw[flow] (cost.south) -- (C.north);
  \draw[solidrel] (A.south) -- (A.south |- star.north);
  \draw[solidrel] (B.south) -- (B.south |- star.north);
  \draw[solidrel] (C.south) -- (C.south |- star.north);
  \draw[solidrel] (star.south -| one.north) -- node[right, note] {divide by $m\ge\sqrt x$} (one.north);
  \draw[solidrel] (one) -- node[below=1pt, note] {\scriptsize\begin{tabular}{@{}c@{}}Landau +\\ zero density\end{tabular}} (grh);
  \draw[solidrel] (grh) -- (rh);
\end{tikzpicture}
\caption{Architecture of the proof (schematic). Top: the principle and the three mechanisms. Middle: the
three theorems of the development that realize them; the remainder of the prime sum occurs in the upper bound (\cref{thm:A,thm:B}) only. The inequalities in the boxes omit the normalization by the dimension and the correction by the index.
Compare with~\cite[Fig.~1]{Eto2026v1}.}
\label{fig:architecture}
\end{figure}
Let $\Lambda$ be the von Mangoldt function: $\Lambda(n)=\log p$ if $n$ is a power $p^e$, $e\in\N$, of a prime $p$, and $\Lambda(n)=0$ otherwise. For a modulus $q_0$ and a prime $d$, let $R(x)$ be the remainder, after subtraction of its expected value, of the sum
of $\Lambda(n)\bigl(1-(\frac nd)\bigr)\bigl(\frac1n-\frac1x\bigr)$ over $n\le x$ with $n\equiv1\pmod{q_0}$, that is, with $q_0$ dividing $n-1$. Here $(\frac nd)$ is the Legendre symbol: it is $1$, $-1$ or $0$ according as $n$ is a non-zero square modulo $d$, a non-square, or divisible by $d$. The proof has the following shape.
\begin{equation*}
\boxed{\;
\begin{aligned}
\text{Riemann hypothesis}
&\Longleftarrow
L(s,\chi)\ne0\ \text{for }\operatorname{Re}s>\tfrac12,\ \text{all characters }\chi&&\text{(functional equation)}\\
&\Longleftarrow
R(x)\le x^{-1/2+\varepsilon}\ \text{for all large }x\in\R&&\text{(\cref{sec:shape})}\\
&\Longleftarrow
m\cdot\mathrm{rem}\le\text{errors without a factor }m,\ \ \sqrt x\le m&&\text{(\cref{sec:chebyshev})}\\
&\Longleftarrow
\text{\cref{thm:A,thm:B,thm:C}.}&&\text{(\crefrange{sec:inert}{sec:sha})}
\end{aligned}\;}
\end{equation*}
In the first line, $\chi$ runs over the Dirichlet characters, the periodic multiplicative functions on the integers, and $L(s,\chi)$ is the corresponding $L$-function, which is $\zeta(s)$ for the trivial character, the character modulo $1$ (definitions in \cref{subsec:landau}). In the third line $m$ is the number of lifts in a tower of theta lifts, and $\mathrm{rem}$ is, up to a known factor and two negligible terms, the remainder $R(x)$.
The errors are $f\,a\log^5b$, in the letters listed below; after the same normalization they are at most $x^{O(\varepsilon)}$, with no
factor $m$ (\cref{subsec:toonesided}). The third line is the \emph{main inequality}. It comes from bounding one quantity from both sides, by three theorems that realize the three mechanisms of \cref{sec:overview} (\cref{fig:architecture}). \textbf{\cref{thm:A}} (short integral forms exist) and \textbf{\cref{thm:B}} (there are enough of them) give an upper bound, in which the prime sum enters
through divisibility. The divisibility comes from a formal group at the primes that do not split in an imaginary quadratic field (\cref{sec:inert}), and it is repeated $m$ times
along the tower (\cref{sec:tower}). \textbf{\cref{thm:C}} (integral forms are long) gives a lower bound, from the product formula. Its price is a bound for denominators, paid by Galois
cohomology (\cref{sec:sha}).

Here, we use the following notation: $x$ (the length of the prime sum), $m$ (the number of lifts), $a=xb$ and $b$ (the two scales of weights), $x_1$ (a far cut-off), $\kappa$ (the
weights), $f$ (the number of places of the auxiliary field $E$), $k$ (the rank of the source forms, an integer much larger than $m$).
Throughout, we set $\N=\{1,2,3,\dots\}$, $\N_0=\N\cup\{0\}$ and let $\PP\subset\N$ be the set of all primes;
$|S|$ denotes the number of elements of a finite set $S$. Powers of logarithms are written as $\log^kb=(\log b)^k$;
they should not be regarded as iterated logarithms. We write $m\asymp\sqrt x$ when $m$ lies between two fixed positive multiples of $\sqrt x$ (in the proof, $\sqrt x\le m\le2\sqrt x$); $A\lesssim B$ when $A\le B$ up to a factor $x^{O(\varepsilon)}$ or a power of $\log b$, as said in each place; and $\approx$ for a rough order of magnitude. All asymptotic statements are for $x\to\infty$.

\section{The main ideas of the proof}\label{sec:overview}
In this section, we explain why each of the three mechanisms is needed.
The elementary models of \crefrange{subsec:whysqrt}{subsec:divisibility} and \cref{fig:factorial,fig:cap} are taken, with
revisions, from the previous exposition \cite[\S2]{Eto2026v1}; \crefrange{subsec:amplify}{subsec:oneineq} are specific to the shortened proof.

\subsection{Why the square root matters}\label{subsec:whysqrt}
The Riemann hypothesis is equivalent to saying that
\begin{equation*}
\sum_{n\le x}\Lambda(n)-x=O(x^{1/2+\varepsilon})\quad\text{as }x\to\infty,\qquad \text{for every}\quad\varepsilon>0.
\end{equation*}
An error $O(x^{\theta})$ with a fixed $\theta<1$ would
already exclude zeros with real part above $\theta$. The exponent $1/2$ cannot be lowered, because $\zeta$ has zeros on the critical line; a proof must
therefore reach the square-root scale, and it cannot go beyond it.

The proof works with a smoothed remainder. In a simplified model it is the sum of $\Lambda(n)\,(\frac xn-1)$ over $n\le x$, less its main term. The Riesz weight $(\frac xn-1)$ makes the
explicit formula absolutely convergent, and under the Riemann hypothesis, this remainder is $O(\sqrt x)$, so the smoothing loses nothing. The sum that the proof actually bounds carries in addition the weight $1-\chi_K(n)$ and a restriction to a residue class (\cref{subsec:landau}); divided by $x$, as
in \cref{subsec:onepage}, the target is its remainder $R(x)$, with $R(x)\le x^{-1/2+\varepsilon}$. One further simplification is available, and it shapes
everything that follows: only an \emph{upper} bound is needed. Heuristically, a zero off the line would make the remainder oscillate with large values of
both signs, and an upper bound alone already forbids the large positive ones; the precise argument is Landau's (\cref{subsec:landau}). Upper bounds are
what divisibility arguments give.

\subsection{What an integer knows about primes}\label{subsec:integer}
Let $A$ be a non-zero integer, and write $v_p(A)$ for the exponent of the prime $p$ in $A$. If $v_p\in\N_0$ satisfy $v_p\le v_p(A)$ for every $p\in\PP$,
that is, if $p^{v_p}$ divides $A$, then only finitely many $v_p$ are non-zero, and
\begin{equation*}
\sum_{p\in\PP}v_p\log p\le\log|A|.
\end{equation*}
This inequality is trivial since the product of the $p^{v_p}$ divides $A$.
What we call Chebyshev's principle is its use. Find an integer that is known in
advance to be divisible by many primes, and whose size can be computed without knowing the primes; then a lower bound for divisibility becomes an upper
bound for a sum over primes. Chebyshev took binomial coefficients: $\binom{2n}{n}$ is divisible by every prime between $n$ and $2n$ and is at most $4^n$, and thus
the sum of $\log p$ over these primes is at most $n\log4$. The factorial gives information on all primes at once: by
Legendre's formula $v_p(a!)=\sum_{e\in\N}\lfloor a/p^e\rfloor$ (where $\lfloor t\rfloor$ is the integer part of $t$), so $\log a!=\sum_{n\le a}\Lambda(n)\lfloor a/n\rfloor$, and comparing $a!$ with binomial
coefficients gives Chebyshev's bounds: for large $x$, the sum $\sum_{n\le x}\Lambda(n)$ lies between two positive multiples of $x$.

There is an arithmetic variant that is closer to the proof. Let $d\equiv3\pmod4$ be a prime, $K=\Q(\sqrt{-d})$ and $\chi_K(n)=(\frac nd)$. Bhargava~\cite{Bhargava2000} defined a
factorial $a!_{\mathcal O_K}$ for the ring of integers $\mathcal O_K$ of $K$, in which each prime ideal is counted through the size of its residue field. Dividing $(a!)^2$
by its norm removes exactly the contributions of the primes that split in $K$ and of the even powers of the inert primes (a prime is \emph{inert} if it remains prime in $\mathcal O_K$; the only ramified prime is $d$; a prime \emph{does not split} if it is inert or ramified):
\[
\log\frac{(a!)^2}{N(a!_{\mathcal O_K})}=\sum_{n\le a}\Lambda(n)\bigl(1-\chi_{K}(n)\bigr)\Bigl\lfloor\frac an\Bigr\rfloor .
\]
The right side is a prime sum over the odd powers of the inert primes (and the powers of $d$), and the left side is the logarithm of an integral object. But this does not come near the
square root. The size of the left side is not known independently of the prime sum; and the floor function loses up to one unit at each $n$, which near the end of the sum is comparable to the
term itself, so that one application of the principle gives the order of magnitude of a prime sum and no more. The proof needs three things: (i) integral
objects with the same divisibility whose size can be computed without knowing the primes (\cref{subsec:divisibility}); (ii) rounding whose cost is negligible (the
end of \cref{subsec:divisibility}); (iii) a way to use the objects many times (\cref{subsec:amplify}).

\subsection{Manufacturing the right divisibility}\label{subsec:divisibility}
Take $a=1000$ and $p=5$. Legendre's formula gives $v_5(1000!)=200+40+8+1=249$. The contributions of the even exponents $e=2,4$ are $40+1=41$; what remains,
$200+8=208$, is the odd-exponent part $\sum_{e\in2\N-1}\lfloor a/p^e\rfloor$ (\cref{fig:factorial}). At a prime $p$ inert in $K$ the residue
field $\mathcal O_K/p$ has $p^2$ elements, so Bhargava's factorial counts only powers of $p^2$, the even exponents, and the quotient above keeps the odd
part. The proof needs a natural source of divisibility by the odd part.

A formal group provides it. Look first at the multiplicative group near $1$. Its logarithm $\log(1+X)=X-X^2/2+\cdots$ has a denominator $p$ at $X^p$,
$p^2$ at $X^{p^2}$, and so on: one factor $p$ for every power of $p$. Differentiate an integral power series $a$ times with respect to the variable
$\log(1+X)$ and evaluate at $0$. The result is $a!$ times a Taylor coefficient, and the denominators of that coefficient cost about $a/(p-1)$, which is all
of $v_p(a!)$. Nothing survives. Now take an elliptic curve with \emph{complex multiplication} (CM) by $K$, that is, one whose endomorphisms form a ring larger than $\Z$, contained in $K$, and a prime $p$ inert in $K$. The curve has a formal group
(its group law, expanded near the origin), and its logarithm can be taken to be $\ell(X)=\sum_jp^{-j}X^{p^{2j}}$. Denominators occur only at the even
powers of $p$; the cost drops to $a/(p^2-1)$; and what survives is $a/(p-1)-a/(p^2-1)=a\gamma_p$, with $\gamma_p=p/(p^2-1)=\sum_{e\in2\N-1}p^{-e}$:
up to rounding, the odd part of the exponent $v_p(a!)$ (\cref{prop:jet}). This is why only the primes that do not split in $K$ are seen, and why every prime sum in this paper
carries the factor $1-\chi_K(n)$.

\input{figures/figstyle}
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[fig, x=0.5mm, y=7.5mm]
  \draw (0,0.4) -- (0,-4.5);
  \draw (0,0.4) -- (215,0.4);
  \foreach \v in {0,50,100,150,200} {\draw (\v,0.4) -- (\v,0.55) node[above, font=\footnotesize] {\v};}
  \foreach \e/\v/\st in {1/200/odd, 2/40/even, 3/8/odd, 4/1/even} {
    \pgfmathsetmacro{\yy}{-\e+0.0}
    \ifnum\e=1 \fill[figdark!80] (0,\yy+0.3) rectangle (\v,\yy-0.3); \fi
    \ifnum\e=3 \fill[figdark!80] (0,\yy+0.3) rectangle (\v,\yy-0.3); \fi
    \ifnum\e=2 \fill[pattern=north east lines, pattern color=figmid] (0,\yy+0.3) rectangle (\v,\yy-0.3);
               \draw[figmid, line width=0.8pt] (0,\yy+0.3) rectangle (\v,\yy-0.3); \fi
    \ifnum\e=4 \fill[pattern=north east lines, pattern color=figmid] (0,\yy+0.3) rectangle (\v,\yy-0.3);
               \draw[figmid, line width=0.8pt] (0,\yy+0.3) rectangle (\v,\yy-0.3); \fi
    \node[anchor=east] at (0,\yy) {$e=\e$:\ \ $\lfloor 1000/5^{\e}\rfloor$};
    \node[anchor=west] at (\v+2,\yy) {$\v$};
  }
  \node[anchor=west, align=left] at (45,-3.45) {%
    \tikz\fill[figdark!80] (0,0) rectangle (4mm,2.5mm);\ odd $e$:\ $200+8=208$\\[3pt]
    \tikz{\fill[pattern=north east lines, pattern color=figmid] (0,0) rectangle (4mm,2.5mm);
          \draw[figmid, line width=0.8pt] (0,0) rectangle (4mm,2.5mm);}\ even $e$:\ $40+1=41$\\[3pt]
    all $e$:\ $v_5(1000!)=200+40+8+1=249$};
\end{tikzpicture}
\caption{From factorials to the inert prime sum (toy model, $a=1000$, $p=5$). Legendre's formula counts $\lfloor a/p^e\rfloor$ for each $e$;
for $p$ inert, Bhargava's factorial of $\mathcal O_K$ removes the even powers. The odd part is $208$, and the quotient of \cref{subsec:integer}
retains twice this contribution. In this
example the first inequality of \cref{prop:jet} gives a valuation of at least $249-1000/24\approx207.3$ for a height-two formal group, close to the odd part; the proof
uses only the weaker general bound $a\,p/(p^2-1)-\lfloor\log_pa\rfloor-1=203.3$. We do not claim that the odd part is a lower bound in general. Taken from~\cite[Fig.~2]{Eto2026v1}.}
\label{fig:factorial}
\end{figure}

The divisibility used is capped. Each odd shift $e$ contributes not $a/p^e$ but $(a/p^e-\kappa)_+$, where $(t)_+=\max(t,0)$. The cap $\kappa$ is the number of derivatives taken in
a second variable that the construction couples to the first: the denominators can be cleared only in the two variables together, and this costs the
smaller of the two counts (\cref{sec:inert}). Summing over inert primes and odd exponents gives
\[
\sum_{p\ \mathrm{inert}}\ \sum_{e\in2\N-1}2\log p\,\Bigl(\frac a{p^e}-\kappa\Bigr)_+ ,\qquad
\Bigl(\frac an-\kappa\Bigr)_+=\kappa\Bigl(\frac{a/\kappa}{n}-1\Bigr)_+ .
\]
The identity on the right is the central dictionary (\cref{fig:cap}): the capped Legendre count is exactly the Riesz weight, for a prime sum of length
$a/\kappa$. The cap makes the sum finite, and it turns divisibility into the smoothed prime sum that Landau's criterion needs.

\input{figures/figstyle}
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[fig]
\begin{axis}[
  width=118mm, height=50mm,
  xmode=log, ymode=log, xmin=1.6, xmax=200, ymin=0.5, ymax=60,
  axis lines=left, xtick={3,9,27,81}, xticklabels={$p$,$p^2$,$p^3$,$p^4$},
  extra x ticks={120}, extra x tick labels={$a/\kappa$}, extra x tick style={tick label style={yshift=-3.5mm}},
  ytick={1}, yticklabels={$\kappa$},
  xlabel={$n$}, every axis x label/.style={at={(ticklabel* cs:1.0)}, anchor=north east, yshift=-8mm},
  clip=false, tick label style={font=\small}, label style={font=\small}]
  \addplot[black!45, line width=0.6pt, domain=2.9:190, samples=120] {120/x};
  \addplot[black, dashed, line width=0.8pt, domain=1.6:200] {1};
  \draw[black] (axis cs:120,0.5) -- (axis cs:120,1);
  \foreach \n in {3,27} {
    \edef\tmp{\noexpand\draw[figdark, line width=2.2pt] (axis cs:\n,1) -- (axis cs:\n,120/\n);}\tmp
    \edef\tmp{\noexpand\fill[figdark] (axis cs:\n,120/\n) circle (2pt);}\tmp
  }
  \foreach \n in {9,81} {
    \edef\tmp{\noexpand\draw[figmid, line width=0.9pt, fill=white] (axis cs:\n,120/\n) circle (2.4pt);}\tmp
  }
  \node[anchor=west, font=\footnotesize, text=figdark] at (axis cs:4.3,40) {$a/p-\kappa$};
  \node[anchor=south, font=\footnotesize, text=figdark] at (axis cs:27,5.0) {$a/p^3-\kappa$};
  \node[anchor=south west, font=\footnotesize, text=figmid] at (axis cs:9.6,15) {even powers: no contribution};
  \node[anchor=south west, font=\footnotesize, text=black!60] at (axis cs:45,2.9) {$a/n$};
\end{axis}
\end{tikzpicture}

\smallskip
$\displaystyle\sum_{e\in2\N-1}\Bigl(\frac a{p^e}-\kappa\Bigr)_+,\qquad
\Bigl(\frac an-\kappa\Bigr)_+=\kappa\Bigl(\frac{a/\kappa}{n}-1\Bigr)_+$
\caption{From capped divisibility to the Riesz weight (schematic: inert $p=3$, $a/\kappa=120$, logarithmic scales, so stem lengths are not to scale; the gray curve and
the dashed cap are guides). Each odd power $p^e<a/\kappa$ contributes its stem $(a/p^e-\kappa)_+$ and even powers contribute nothing: a sum
of discrete terms, not an area. One cap is drawn for all $e$; in the construction the cap is the weight of a partner place and may change with $e$. By the identity, this is $\kappa$ times the Riesz weight of a prime sum of length $a/\kappa$
(\cref{subsec:places}). Taken from~\cite[Fig.~3]{Eto2026v1}.}
\label{fig:cap}
\end{figure}

The cap does one more thing, and it is what separates this proof from Chebyshev's. Later $a$ is very large, $a=x\,b$ with $b\approx e^{x^\varepsilon}$, and
the cap $\kappa=b$ brings the length $a/\kappa$ of the prime sum back to $x$. Thus, the order of differentiation and the range of the primes are on
different scales: the divisibility is counted in units of size $b$, while only comparatively small primes take part. Rounding to integers then costs at most
one unit for each prime power that takes part, which is negligible against the terms themselves. In Chebyshev's argument the two scales coincide, near the end of the sum the rounding loss is as large as
the term, and this is why it stops at the order of magnitude.

The size is that of a derivative of order $a$ of an entire function of Gaussian growth, given by Cauchy's estimate; the primes of the sum do not occur in it. One
ingredient makes it match the primes to the last constant. The expected value of the prime sums contains a constant involving $L'/L(1,\chi_K)$. The computed
size contains a period of the elliptic curve, and by Kronecker's limit formula this period carries exactly the same $L'/L(1,\chi_K)$. An approximate match
would not do, since after the amplification below an error $\Delta$ in the constant, in the unfavourable direction, would be multiplied by $m\approx\sqrt x$ (\cref{subsec:size}). Thus, the
primes enter through divisibility, and their mean value through a period: an identity fixes it with an accuracy that no inequality could provide. What must match exactly is this one constant; the far larger main term of \cref{subsec:oneineq} is never computed.

\subsection{Amplifying the gain}\label{subsec:amplify}
One such object proves little. The comparison of its divisibility with its size has errors, and after normalization (division by the length of the sum
and the number of places involved) these errors are larger than the quantity of interest: the bound obtained for $R(x)$ is a power of $\log b$, weaker than
the trivial one.

The proof gains precision by repetition. It builds a tower of $m$ \emph{theta lifts}, each an integral operator whose kernel is a theta
function. Each lift brings the same derivatives, hence the same divisibility and the same prime sum, once more. The outcome (\cref{subsec:oneineq}) is an
inequality
\[
m\cdot(\text{remainder})\ \le\ (\text{budget}),
\]
in which the remainder of the prime sum is counted $m$ times, while the right side, the total of all errors that the argument can afford, is not
multiplied: in the unit of one construction it stays below a fixed power of $\log b$, for every $m$ that the proof admits.
After normalization this reads $R(x)\lesssim1/m$, up to factors $x^{O(\varepsilon)}$. To reach the square root one needs $m\approx\sqrt x$.

Why does the proof stop there? Because the budget must also pay for the tower. Each lift has a cost, and, in our reading of the development's comparisons, the cost of one lift is proportional to $m$:
the quantities that absorb what has been multiplied by $m$ (a level whose logarithm is proportional to $m$, an operator whose degree is proportional to
$m$) recur in every lift. Hence, the tower costs about $m^2$, in units in which the budget is $x$, and the comparisons of the proof hold only for $m^2\lesssim x$. A conceptual error model is
\[
R(x)\ \lesssim\ \frac1m+\frac mx\qquad(\text{up to factors }x^{O(\varepsilon)}),
\]
which is of size $x^{-1/2}$ for $m\approx\sqrt x$ (\cref{fig:sqrt}): a linear gain meets a quadratic cost~\cite{Rubinstein2026outline,Flamandzki2026}. Numerical analysts know this balance from difference quotients: with step $h$ and rounding level $\eta$ the error is about $h+\eta/h$, smallest for $h\approx\sqrt\eta$; here $h=1/m$ and $\eta=1/x$.
Stepanov's method for curves over finite fields has a balance of the same type, between the order of vanishing of an auxiliary polynomial and its degree,
and Alp\"oge's note describes his proof as a descendant of it~\cite{Alpoge2026note}; in our reading of the shortened proof the kinship is the type of
balance, not a shared argument. The model is a summary, not a proof (\cref{subsec:ledger}).

\input{figures/figstyle}
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[fig]
\begin{axis}[
  width=105mm, height=44mm,
  xmin=0, xmax=4, ymin=0, ymax=5.5,
  axis lines=left,
  xlabel={$u=m/\sqrt x$}, ylabel={bound for $R(x)$, in units of $x^{-1/2}$},
  xtick={0,1,2,3,4}, ytick={0,1,2,3,4,5},
  tick label style={font=\small}, label style={font=\small},
  clip=false]
  \fill[figlight] (axis cs:1,0) rectangle (axis cs:2,5.5);
  \node[font=\footnotesize, anchor=north] at (axis cs:1.5,5.45) {the development};
  \addplot[figmid, line width=1.1pt, densely dashed, domain=0.19:4, samples=120] {1/x};
  \addplot[figdark, line width=1.1pt, dashdotted, domain=0:4] {x};
  \addplot[black, line width=1.6pt, domain=0.2:4, samples=160] {1/x+x};
  \node[anchor=west, font=\footnotesize, text=figmid] at (axis cs:2.6,0.75) {gain: $1/m$};
  \node[anchor=west, font=\footnotesize, text=figdark] at (axis cs:2.9,2.45) {cost: $m/x$};
  \node[anchor=west, font=\footnotesize] at (axis cs:4.05,4.25) {sum};
  \fill (axis cs:1,2) circle (2pt);
  \draw[black!70] (axis cs:1,2) -- (axis cs:2.15,4.8) node[anchor=west, font=\footnotesize, text=black] {minimum at $m\approx\sqrt x$};
\end{axis}
\end{tikzpicture}
\caption{Why the square root appears (conceptual model; $u=m/\sqrt x$; constants and factors $x^{O(\varepsilon)}$ omitted). Falling branch: the remainder is
multiplied by $m$ while the error budget is not. Rising branch: the cost of the tower, which grows like $m^2$ against a budget proportional to $x$; it
stands for several comparisons of the development (\cref{subsec:ledger}). Shaded: the band $\sqrt x\le m\le2\sqrt x$ chosen by the development.}
\label{fig:sqrt}
\end{figure}

\subsection{Paying for the amplification}\label{subsec:paying}
The inequality above needs a second ingredient: a \emph{lower} bound for the size of integral objects, the analogue of $|N|\ge1$ for a non-zero integer.
That is where the cost arises. The objects of the tower are spaces of functions with an integral structure, and inside them the lifts form a subspace. The
lower bound requires projecting integral vectors onto that subspace, and a projection of an integral vector need not be integral. A two-line example: in
$\Z^2$, project onto the line spanned by $(1,2)$. The image of $(1,0)$ is $(1,2)/5$, so the projection has denominator $5$, the index of
$\Z(1,2)\oplus\Z(2,-1)$ in $\Z^2$. Denominators of this kind measure how far an integral structure is from splitting along a subspace, and for the
tower they are not a priori small.

Number theory measures such denominators by obstruction groups attached to Galois representations (Selmer groups, cohomology groups that measure the obstruction to patching local solutions into a global one; a method of Ribet turns a denominator
into an element of one). The development does not estimate the groups that first arise. It changes them: it twists the lift by an auxiliary character, chosen separately
for each prime, so that the twisted obstruction group is short. What is left splits under complex conjugation into an odd and an even part. The odd part
is bounded by classical tools. For the even part, where the notoriously hard conjecture of Vandiver lives, no direct quantitative bound is needed (\cref{sec:sha})~\cite{Flamandzki2026}.

\subsection{One inequality}\label{subsec:oneineq}
The three mechanisms meet in a single inequality. One quantity, the volume of a family of integral forms after $m$ lifts, corrected by a measure of
their integrality, is bounded from both sides. It is bounded from above, because short integral forms exist, and enough of them: their size is a main term,
less $m$ times the remainder of the prime sum (divisibility and amplification; \cref{thm:A,thm:B} of \cref{sec:chebyshev}). It is bounded from below, because integral
forms cannot all be short: the volume is at least the same main term (\cref{thm:C}; cost control is what makes this bound affordable).

The two bounds contain the same main term because they are one computation read in opposite directions~\cite[\S9]{Rubinstein2026outline}. The upper bound uses an upper bound
for the size of the numbers (Cauchy's estimate) and a lower bound for their divisibility. The lower bound uses an exact formula for the size of one
non-zero algebraic number, a determinant, and an upper bound for its divisibility: the divisibility found before is attained. The product formula, which
says that a non-zero algebraic number cannot be small at all its conjugates and highly divisible at once, turns this into a lower bound with the same main
term. In Chebyshev's argument this step is invisible: a non-zero integer has $|A|\ge1$.

Thus, the main term cancels without ever being computed. What is left is $m\cdot(\text{remainder})\le(\text{budget})$, the main inequality.

\section{Reduction to a one-sided bound}\label{sec:shape}
This section makes precise the target of \cref{subsec:whysqrt}: an upper bound for a sum over primes, of square-root quality, and nothing more.

\subsection{The one-sided criterion}\label{subsec:landau}
Fix a modulus $q_0$ and a prime $d\equiv3\pmod4$ not dividing $q_0$ (later $d\equiv7\pmod8$), and write $K=\Q(\sqrt{-d})$ and $\chi_K(n)=(\frac nd)$.
The weight
\[
\lambda(n)=\Lambda(n)\bigl(1-\chi_K(n)\bigr)\ \text{ if } n\equiv1\pmod{q_0},\qquad \lambda(n)=0\ \text{ otherwise},
\]
is, for $n\equiv1\pmod{q_0}$, $2\log p$ on the odd powers of the primes inert in $K$, $\log d$ on the powers of $d$, and $0$ on everything else; in
particular $\lambda\ge0$. The quantity to
be bounded is the remainder
\begin{equation}\label{eq:R}
R(x)=R^{(d)}_{q_0}(x)=\sum_{n\le x}\lambda(n)\Bigl(\frac1n-\frac1x\Bigr)-\frac{\log x}{\varphi(q_0)}-c_{q_0} ,
\end{equation}
where $\varphi(q_0)$ is the number of residue classes modulo $q_0$ that are prime to $q_0$, and $c_{q_0}$ is the constant for which $R(x)\to0$ as $x\to\infty$. For a modulus $q$ prime to $d$ we write $R_q$ and $c_q$ for the same objects with $q$ in place of $q_0$ (the constant exists because $d$ does not divide $q$); only $q=q_0$ and $q=1$ are used. In particular,
$R_1$ has the weight $\Lambda(n)(1-\chi_K(n))$ on all $n$. The weight $\frac1n-\frac1x=\frac1x(\frac xn-1)$ is the Riesz weight of \cref{subsec:whysqrt}, divided by
$x$. Three features of~\cref{eq:R} are forced by the way the bound will be proved, and each is explained in its place: the sum runs over a residue class, and
the character whose zeros are at stake does not occur in it (\cref{subsec:grhfirst,subsec:places}); only primes that do not split in $K$ are counted (\cref{sec:inert}); and the weight is the Riesz weight
(\cref{subsec:divisibility}).

A \emph{Dirichlet character} modulo $q$ is a homomorphism $\psi:(\Z/q)^\times\to\C^\times$ from the invertible residues modulo $q$ to the non-zero complex numbers, extended to all integers by $\psi(n)=0$ when $\gcd(n,q)>1$;
it is \emph{principal} if it takes only the values $0$ and $1$. Its \emph{$L$-function} is $L(s,\psi)=\sum_{n\in\N}\psi(n)n^{-s}$ for $\operatorname{Re}s>1$,
continued meromorphically to $\C$, with a pole (at $s=1$) exactly when $\psi$ is principal; for $q=1$ it is $\zeta$. The symbol $\chi_K$ is a Dirichlet character
modulo $d$.

For $\operatorname{Re}s>1$ one has $\sum_n\lambda(n)n^{-s}=\frac{s}{\varphi(q_0)(s-1)}+G(s)$, where
\[
G(s)=\frac1{\varphi(q_0)}\Bigl(\sum_{\psi\bmod q_0}\Bigl(\frac{L'}{L}(s,\psi\chi_K)-\frac{L'}{L}(s,\psi)\Bigr)-1\Bigr),
\]
the sum is over the Dirichlet characters modulo $q_0$, and the pole of the principal character is removed. The constant is $c_{q_0}=\operatorname{Re}G(1)$.

\begin{theorem}[one-sided criterion]\label{thm:landau}
Let $q_0\in\N$ be a multiple of $8$, let $d_0\in\N$ with $d_0\equiv7\pmod 8$ be prime to $q_0$, and let $\beta>\frac12$. Suppose that for every prime $d\equiv d_0\pmod{q_0}$ there is $x_0(d)$ with
\[
R^{(d)}_{q_0}(x)\le x^{\beta-1}\qquad\text{for all }x\ge x_0(d).
\]
Then, $L(s,\psi)\ne0$ for every Dirichlet character $\psi$ modulo $q_0$ and every $s\ne1$ with $\operatorname{Re}s>\beta$.
\end{theorem}
The hypothesis is an upper bound only, and it need not be uniform in $d$. The proof has a classical core and one extra step.

\emph{The classical core.} Put $\mathcal E(v)=R(e^v)$. Its Laplace transform is
\[
\int_0^\infty \mathcal E(v)\,e^{(1-s)v}\,\dd v=\frac{G(s)/s-c_{q_0}}{s-1},
\]
a meromorphic function on $\C$. It has no pole at $s=1$, because $c_{q_0}=\operatorname{Re}G(1)$ and $G(1)$ is real. At a point $\rho\ne1$ with
$\operatorname{Re}\rho>0$ it has at most a simple pole, with residue
\begin{equation}\label{eq:residue}
r(\rho)=\frac{1}{\varphi(q_0)\,\rho(1-\rho)}\sum_{\psi\bmod q_0}\Bigl(\operatorname{ord}_\rho L(\cdot,\psi)-\operatorname{ord}_\rho L(\cdot,\psi\chi_K)\Bigr).
\end{equation}
Here $\operatorname{ord}_\rho$ is the order of vanishing at $\rho$. Suppose for a moment that the twisted functions $L(s,\psi\chi_K)$ contribute nothing. Then, two positivity statements meet. First, at a real point
$\beta<\rho<1$ the residue is $\ge0$, since $\rho(1-\rho)>0$. Second, the one-sided bound says that $(Ce^{\beta v}-\mathcal E(v)e^{v})\,\dd v$ is a positive
measure for a suitable constant $C$. By a lemma of Landau, the analogue for Laplace transforms of Pringsheim's theorem on power series with non-negative coefficients, the Laplace transform of a positive measure has a singularity at the real point of its abscissa
of convergence; see~\cite[Lemma~15.1]{MontgomeryVaughan2007} for functions and~\cite[Ch.~II, Thm.~5b]{Widder1941} for measures. If the abscissa were a
real number $\alpha>\beta$, the transform of our measure would have residue $-r(\alpha)\le0$ there, while positivity of the measure forces a residue
$\ge0$; thus it would be regular at $\alpha$, against the lemma. Hence, the transform converges, and is analytic, in $\operatorname{Re}s>\beta$; all residues
$r(\rho)$ vanish there, and by~\cref{eq:residue} no $L(s,\psi)$ has a zero with $\operatorname{Re}s>\beta$. This is Landau's method for sums of one
sign; note that it is not a Tauberian argument, and that it needs no information on real zeros of $L(s,\psi)$, which have residues of the right sign.

\emph{The extra step: the price of the twist.} Zeros of the twisted functions $L(s,\psi\chi_K)$ enter~\cref{eq:residue} with the opposite sign, and
could cancel the zero one wants to exclude or spoil the sign on the real axis. The proof removes them by the choice of $d$. Given a hypothetical zero $\rho$,
it suffices to find one prime $d\equiv d_0\pmod{q_0}$ for which no $L(s,\xi\chi_K)$, $\xi$ modulo $q_0$, with $K=\Q(\sqrt{-d})$, vanishes in the box
$\{\operatorname{Re}s\ge\beta,\ |\operatorname{Im}s|\le|\operatorname{Im}\rho|\}$. Such a $d$ exists by an unconditional zero-density estimate for quadratic
twists: for fixed $\omega>0$ and $H$, the number of primes $d\le X$ in the class for which some $L(s,\xi\chi_K)$ has a zero with
$\operatorname{Re}s\ge\frac12+9\omega$, $|\operatorname{Im}s|\le H$ is $O(X^{1-\omega/2})$, whereas the primes of a residue class are too many for that
(the sum of $\log p/p$ over them diverges). Far stronger density estimates are classical (Jutila~\cite[Thm.~2]{Jutila1975}, Heath-Brown~\cite[Thm.~3]{HeathBrown1995});
the development proves the weak form it needs from the P\'olya--Vinogradov inequality, and the condition $d\equiv7\pmod8$ enters through quadratic
reciprocity. Which $d$ is chosen is not under control; this is why the bound is required for every prime of the class.

Two remarks. The restriction $\beta>\frac12$ in \cref{thm:landau} comes only from the density estimate; Landau's lemma would accept any $\beta>0$. (This concerns the range in which the criterion can be applied. Why the bound that is fed into it has the exponent $\frac12$ is a separate matter, decided in \cref{sec:chebyshev,sec:tower}.) And the
twist is a burden for the criterion, not a help: with the weight $\Lambda(n)$ alone the extra step would disappear. The twist is there because the
divisibility of \cref{sec:inert} sees only the primes that do not split in $K$. For complete proofs of both steps, and for these observations, we refer to
Rubinstein's outline~\cite[\S\S1--4]{Rubinstein2026outline}.

\subsection{Why the Riemann hypothesis comes last}\label{subsec:grhfirst}
\begin{theorem}[one-sided bound]\label{thm:onesided}
Let $q_0\in\N$ be a multiple of $18480$, let $d\equiv q_0/2-1\pmod{q_0}$ be a prime, and let $\varepsilon>0$. Then, $R^{(d)}_{q_0}(x)\le x^{-1/2+\varepsilon}$ for all sufficiently large $x\in\R$.
\end{theorem}
Given a character $\chi$ modulo $q$ and a point $\rho\ne1$ with $\operatorname{Re}\rho>\frac12$, take $q_0=18480\,q$ and $d_0=9240\,q-1$; then
\cref{thm:onesided,thm:landau}, with $\frac12<\beta<\operatorname{Re}\rho$, show that the character modulo $q_0$ induced by $\chi$ has
$L(\rho,\cdot)\ne0$, and $L(s,\chi)$ differs from it by finitely many Euler factors. We thus obtain the following.
\begin{theorem}[main theorem of the development]\label{thm:grh}
For every Dirichlet character $\chi$ and every $s$ with $\operatorname{Re}s>\frac12$, $L(s,\chi)\ne0$, except for the pole at $s=1$ of a principal character.
\end{theorem}
The Riemann hypothesis is the case of the trivial character (modulus $1$), together with the functional equation: if $\zeta(s)=0$ at a non-trivial zero, the completed
zeta function vanishes at $s$ and at $1-s$, and \cref{thm:grh} gives $\operatorname{Re}s\le\frac12$ and $1-\operatorname{Re}s\le\frac12$. The same
argument, with $\chi$ and $\bar\chi$, puts the zeros of every $L(s,\chi)$ in the critical strip $0<\operatorname{Re}s<1$ on the line $\operatorname{Re}s=\frac12$.
This last statement is the \emph{generalized Riemann hypothesis for Dirichlet $L$-functions}.

Thus, the development proves the generalized Riemann hypothesis for Dirichlet $L$-functions first, and the Riemann hypothesis is a corollary. This is not a
matter of presentation. \emph{The character $\chi$ whose $L$-function is at stake occurs nowhere in the construction}: the modulus $q$ enters only through $q_0$, and $\chi$ is used
once, at the very end, to strip Euler factors. (Other characters do occur, and they are auxiliary: the quadratic character $\chi_K$ in the weight, and the Hecke characters chosen as twists in
\cref{sec:sha}. The characters modulo $q_0$, the one induced by $\chi$ among them, enter only the criterion of \cref{subsec:landau}, through the Laplace transform of
the residue-class sum.) Conversely, within the present construction, restricting attention to $\zeta$ alone saves almost nothing: with $q=1$ the same argument still treats all
characters modulo $18480$ at once, because the bound is a bound for a residue class, and its Laplace transform sees the zeros of all of them. (The factors of $18480=2^4\cdot3\cdot5\cdot7\cdot11$ serve the construction, not the character; for instance they make all primes below $13$ split in $K$.)

\subsection{The residue class and the total remainder}\label{subsec:places}
The aim of this subsection is to turn a congruence condition on places into the residue-class condition on the integers of the prime sum. The objects needed are few. Besides $K=\Q(\sqrt{-d})$, which is fixed, there is a CM field (a totally imaginary quadratic extension of a totally real field) that grows with $x$:
\[
E=K(\zeta_{q_1}),\qquad q_1=q_0\cdot3^{e_3}\cdot2^{e_2},\qquad 2^{e_2}=m^{22},
\]
where $m$, the number of lifts of \cref{sec:tower}, is the least power of $2$ with $m\ge\sqrt x$ (so that $\sqrt x\le m\le2\sqrt x$), and $3^{e_3}$ is a small power of $3$. Its set $\Phi$ of complex places (pairs of complex conjugate embeddings $E\to\C$) is identified with
$\operatorname{Gal}(E/K)\cong(\Z/q_1)^\times$, so $\Phi$ is a group, an integer $\nu$ prime to $q_1$ acts on it, and it has $f=|\Phi|\ge x^{11}$ elements. 

Let $x\in\N$ be the point where $R$ is to be bounded, and choose $x_1,b\in\N$ with $x\le x_1\le b$,
$\log x_1\approx x^{\varepsilon/6}$ and $\log b\approx x^{\varepsilon}$; put $a=xb$. (Precisely: $x^{10^6}\le x_1$, $x_1^{10^6}\le b$ and $x^\varepsilon\le\log b\le x^\varepsilon+1$; moreover $b$ is chosen as a multiple of $q_1x_1$, so that $a/x_1\in\N$.) Let $\Phi_a\subset\Phi$ be the places in the class $1$ modulo $q_0$, and
let $\Phi_b$ be a chosen set of places in the class $-1$, with $|\Phi_a|\le|\Phi_b|\log b$ (a set without short additive relations, of Behrend type;
this is used only for \cref{thm:C}, in the sharpness of divisibility and in a local loss).
\begin{definition}[weights, prime sums, total remainder]\label{def:rem}
The \emph{weight} of a place $\tau$ is $\kappa(\tau)=b$ if $\tau\in\Phi_b$, and $\kappa(\tau)=a/x_1$ otherwise. For a place $\sigma$ and $y>0$ the \emph{prime sum} is
\begin{equation}\label{eq:sfin}
s_{\mathrm{fin}}(y,\sigma)=\sum_{1\le\nu\le a}\Lambda(\nu)\bigl(1-\chi_K(\nu)\bigr)\Bigl(\frac y\nu-\kappa(-\nu\cdot\sigma)\Bigr)_+ ,
\end{equation}
where $-\nu\cdot\sigma$ is the translate of $\sigma$ by $-\nu$ (and $\sigma$ itself if $\nu$ is not prime to $q_1$). With
$s_{\mathrm{main}}=a\bigl(\log a-\frac1f\sum_{\tau\in\Phi}\log\kappa(\tau)+c_1\bigr)$, where $c_1$ is the constant of $R_1$, the \emph{total remainder} is
\[
\mathrm{rem}=\sum_{\tau\in\Phi_a}\bigl(s_{\mathrm{fin}}(a,\tau)-s_{\mathrm{main}}\bigr).
\]
\end{definition}
The cap in the $\nu$-th term of~\cref{eq:sfin} is the weight of a \emph{partner} place, the translate of $\sigma$ by $-\nu$. This is the capped divisibility of
\cref{subsec:divisibility}, which \cref{sec:inert} will produce; here it is part of the definitions. (No $\nu$ that is not prime to $q_1$ contributes, since non-split
primes are prime to $q_1$.)

Since $(\frac a\nu-b)_+=a(\frac1\nu-\frac1x)_+$ and $(\frac a\nu-\frac a{x_1})_+=a(\frac1\nu-\frac1{x_1})_+$, a term of~\cref{eq:sfin} with $y=a$ is a Riesz
weight of length $x$ if the partner of $\sigma$ lies in $\Phi_b$, and of length $x_1$ if not. For $\tau\in\Phi_a$ the partner $-\nu\cdot\tau$ lies in the class
$-\nu$, so it can lie in $\Phi_b$ only if $\nu\equiv1\pmod{q_0}$; and for such $\nu$ exactly $|\Phi_b|$ of the places $\tau\in\Phi_a$ have their partner in
$\Phi_b$. Summing over $\Phi_a$ therefore gives
\begin{gather*}
\sum_{\tau\in\Phi_a}s_{\mathrm{fin}}(a,\tau)=a\Bigl(|\Phi_b|\bigl(S_{q_0}(x)-S_{q_0}(x_1)\bigr)+|\Phi_a|\,S_1(x_1)\Bigr),\\
S_q(y)=\sum_{\substack{\nu\le y\\ \nu\equiv1\ (\mathrm{mod}\,q)}}\Lambda(\nu)\bigl(1-\chi_K(\nu)\bigr)\Bigl(\frac1\nu-\frac1y\Bigr).
\end{gather*}
This is where the residue class comes from: a congruence condition on places turns into a congruence condition on the integers that are summed
(this is Rubinstein's two-scale identity~\cite[Prop.~9.2]{Rubinstein2026outline}).
Subtracting the expected values $s_{\mathrm{main}}$, one obtains for the total remainder the identity
\begin{equation}\label{eq:rem}
\mathrm{rem}=a\Bigl(|\Phi_b|\bigl(R_{q_0}(x)-R_{q_0}(x_1)\bigr)+|\Phi_a|\,R_1(x_1)\Bigr).
\end{equation}
(The logarithms match because $f=\varphi(q_0)|\Phi_a|$; the constant $c_{q_0}$ cancels between $x$ and $x_1$.) Hence, an upper bound for
$\mathrm{rem}$ is an upper bound for $R_{q_0}(x)$, up to the two terms at the far cut-off $x_1$. Those are harmless: the prime number theorem in
arithmetic progressions, for the two fixed moduli $q_0$ and $1$, gives $|R(x_1)|\le(\log x_1)^{-B}$ for every $B$, and since $\log x_1$ is a power of $x$
this is at most $x^{-2}$~\cite[\S10]{Rubinstein2026outline}. The second cut-off exists so that the divisibility has to be controlled only for primes
below $x_1$, at the price of two terms that the prime number theorem pays.

\section{The main inequality}\label{sec:chebyshev}
\cref{sec:shape} reduced everything to an upper bound for the total remainder $\mathrm{rem}$ of~\cref{eq:rem}. This section derives that bound
from three theorems, one for each mechanism of \cref{sec:overview}. The deductions are short, and we give them in full.

\subsection{Heights and Liouville's inequality}\label{subsec:height}
Chebyshev's principle (\cref{subsec:integer}) says that a non-zero integer divisible by many prime powers is large. For algebraic numbers the same is true
if size is measured at all complex embeddings and divisibility at all primes; this is the product formula. The development packages it as follows. Let
$\mathcal J$ be the set of pairs $\iota=(\ell,j)$, where $\ell\in\PP$ and $j$ is a field isomorphism from $\C$ to an algebraic closure of the field $\Q_\ell$ of $\ell$-adic numbers. Each $\iota\in\mathcal J$ gives $\C$ an
$\ell$-adic absolute value, $|z|_\iota=|j(z)|_\ell$.
\begin{definition}[height]\label{def:height}
A family of complex numbers $(y_\iota)_{\iota\in\mathcal J}$ has \emph{height at most $c$} if there are $H\in\C\setminus\{0\}$,
$\alpha\in\R$ and $h_\ell\in [0,\infty)$ for $\ell\in\PP$, with
\begin{equation*}
|\sigma(H)|\le e^{\alpha}\ \text{ for all }\sigma\in\operatorname{Aut}(\C),\quad |H\,y_\iota|_\iota\le\ell^{\,h_\ell}\ \text{ for all }\iota=(\ell,j)\in\mathcal J,\quad
\alpha+\sum_{\ell\in\PP}h_\ell\log\ell\le c .
\end{equation*}
\end{definition}
The sum is a series of non-negative terms; the condition says that every finite partial sum satisfies the inequality. Here, $\operatorname{Aut}(\C)$ is the group of all field automorphisms of $\C$ (they are not assumed to be continuous), and $H$ is a common denominator: after multiplication by $H$ the numbers $y_\iota$ are small at every prime, and $H$ itself is small at every conjugate.
The number $y_\iota$ may change with $\iota$; this freedom is used in \cref{sec:sha}.
Heights add under products. The only fact needed about them is the following.
\begin{lemma}[Liouville's inequality]\label{lem:liouville}
If a constant family $y_\iota=z\ne0$ has height at most $c$, and $|\sigma(z)|\le e^{c'}$ for all $\sigma\in\operatorname{Aut}(\C)$, then $0\le c+c'$.
\end{lemma}
\begin{proof}
The images of $Hz$ under $\operatorname{Aut}(\C)$ are bounded by $e^{\alpha+c'}$, so $Hz$ is algebraic (the images of a transcendental number are
unbounded). It is non-zero, all its conjugates are at most $e^{\alpha+c'}$, and $|Hz|_\iota\le\ell^{h_\ell}$ at every prime; the product formula for
its norm gives $0\le\alpha+c'+\sum_{\ell\in\PP}h_\ell\log\ell$.
\end{proof}
Everything in the proof that plays arithmetic against analysis passes through this lemma.

\subsection{Covolume and index}\label{subsec:compared}
The proof needs to control divisibility not only for individual numbers but for a whole space of functions at once. The object that makes this possible is
a determinant. Let $V$ be a complex vector space of finite dimension $D$; in the proof it is a space of automorphic forms, the \emph{target forms} (the target of
the maps $P_s$ below; the tower of lifts starts from $V$). It comes with two structures. The first is a \emph{lift}: a linear map $\Theta$ from $V$ to a space with an inner product, the composite of $m$ theta lifts (\cref{sec:tower}). The \emph{size} of $v\in V$ is
$\|\Theta v\|$, and it must be controlled at every conjugate, that is, for $\sigma(\Theta v)$ for all $\sigma\in\operatorname{Aut}(\C)$.
The second is \emph{integrality}: for each $\iota$, a submodule of vectors of $V$ that are \emph{integral at $\iota$}.
\begin{definition}[covolume and index]\label{def:covolume}
Let $y=(y_1,\dots,y_n)$ be a family of vectors of $V$. It has \emph{covolume at most $c$} if $|\det(\langle\sigma\Theta y_i,\sigma\Theta y_j\rangle)_{i,j}|\le e^{c}$ for all $\sigma\in\operatorname{Aut}(\C)$.
It has \emph{index at most $\delta$} if there are $\delta_\ell\in[0,\infty)$ for $\ell\in\PP$, with $\sum_{\ell\in\PP}\delta_\ell\log\ell\le\delta$, such that, for every $\iota$, some
matrix $u$ with $\ell$-integral entries and $|\det u|_\iota\ge\ell^{-\delta_\ell}$ makes all the combinations $\sum_{r=1}^nu_{ir}y_r$ integral at $\iota$.
\end{definition}
Thus, $c$ bounds the logarithm of the squared volume of the parallelotope spanned by the lifts, uniformly over conjugates. This is a Gram determinant in the
literal sense, and Hadamard's inequality applies: if $\|\sigma\Theta y_i\|^2\le e^{L}$ for all $i$ and $\sigma$, then $y$ has covolume at most $nL$. The
index $\delta$ measures how far the family is from being integral.
The words ``lattice'', ``covolume'' and ``index'' are used by analogy. There is no $\Z$-lattice here and no index of groups; there is a family of local
integral structures, one for each prime. In our reading this is the language of Arakelov geometry: the local structures play the role of a Hermitian
vector bundle over a ring of integers, and what follows corresponds to Bost's slope inequality~\cite{Bost2001} in the top exterior power. The original
development phrased its argument with slopes, the shortened one with Gram determinants~\cite[p.~6]{Rubinstein2026outline}.

\subsection{Theorems A, B and C}\label{subsec:ABC}
The data of \cref{subsec:places} determine the space $V$, a second space $S$ of \emph{source forms} with its own notion of integrality, and a family
of linear maps $P_s:S\to V$, the translates $P_s=sP$ of one map $P$ by the elements $s$ of a finite group $\Gamma$ that acts unitarily on $V$ (\cref{subsec:secondmoment}). They also determine a positive number
$\mathsf M$, the \emph{main amount}; its definition is in \cref{subsec:size}, and its value will not matter. Write
\[
F=f\,a\,\log^4b
\]
for the unit of error. Recall $a=xb$, $\log b\approx x^\varepsilon$, and that $\mathrm{rem}$ is the total remainder of~\cref{eq:rem}.
\begin{lettertheorem}{A}[short integral forms span]\label{thm:A}
The space $S$ is spanned by forms $\varphi$ that are integral at every $\iota$ and satisfy
\[
\|\sigma\Theta(P_s\varphi)\|^2\le\exp\bigl(\mathsf M-m\cdot\mathrm{rem}+F\bigr)\qquad\text{for all }s\in\Gamma\text{ and all }\sigma\in\operatorname{Aut}(\C).
\]
Moreover, for every finite $T\subset\Gamma$, every family of vectors taken from the images under $P_s$, $s\in T$, of integral forms has index at most
$2\,|T|\dim S\cdot f\,a\,\log^3b$.
\end{lettertheorem}
\begin{lettertheorem}{B}[enough forms]\label{thm:B}
There is a set $T\subset\Gamma$ with $|T|\dim S\le5\,D\log(1+2b^2)$ such that the images $P_s(S)$, $s\in T$, span a subspace of $V$ of dimension at least
$(1-4/b^2)\,D$.
\end{lettertheorem}
\begin{lettertheorem}{C}[integral forms are long]\label{thm:C}
Let $y_1,\dots,y_n\in V$ be linearly independent, with $n\ge(1-4/b^2)D$, of index at most $\delta$ and covolume at most $c$. Then,
\[
D\,(\mathsf M-3F)\le c+2\delta .
\]
\end{lettertheorem}
\cref{thm:A} is a construction: it produces integral vectors that are short. \cref{thm:C} is an obstruction: integral vectors cannot all be short. The
remainder enters only on one side. In \cref{thm:A} the term $-m\cdot\mathrm{rem}$ is not a hypothesis on the primes; it is the upper bound for the size of the forms that
are constructed, rewritten: their values are as large as the \emph{expected} value of the prime sums predicts, and they are divisible by as much as the
\emph{actual} prime sums say (\cref{sec:inert}), so that after division the size is the main amount less $m$ times the remainder (\cref{sec:tower}). \cref{thm:C} does not involve the remainder
$\mathrm{rem}$: the primes enter it only through the main amount $\mathsf M$, by the same formula as in \cref{thm:A}.

\subsection{Proof of the main inequality}\label{subsec:deduction}
\begin{theorem}[main inequality]\label{thm:star}
$m\cdot\mathrm{rem}\le f\,a\,\log^5b$.
\end{theorem}
\begin{proof}
Take $T$ from \cref{thm:B}. Among the vectors $P_s\varphi$, with $s\in T$ and $\varphi$ a short integral form as in \cref{thm:A}, choose a basis $y_1,\dots,y_n$
of their span; thus $(1-4/b^2)D\le n\le D$. By Hadamard's inequality and \cref{thm:A} the family $y$ has covolume at most $n(\mathsf M-m\cdot\mathrm{rem}+F)$,
and by \cref{thm:A,thm:B} it has index at most $\delta=10\,D\log(1+2b^2)\,f\,a\log^3b$. \cref{thm:C} gives
\[
D\,(\mathsf M-3F)\ \le\ n\,(\mathsf M-m\cdot\mathrm{rem}+F)+2\delta .
\]
Since $n\le D$ and $\mathsf M+F\ge0$, the right side is at most $D(\mathsf M+F)-n\,m\cdot\mathrm{rem}+2\delta$. The main amount cancels:
\[
n\,m\cdot\mathrm{rem}\ \le\ 4DF+2\delta .
\]
Finally $D\le2n$, since $n\ge(1-4/b^2)D$, and thus $m\cdot\mathrm{rem}\le8F+40\log(1+2b^2)\,f\,a\log^3b$, which is at most $f\,a\log^5b$ since $b$ is large (recall $\log b\approx x^\varepsilon$, and $x$ is large).
\end{proof}
\input{figures/figstyle}
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[fig, x=1mm, y=1mm]
  \draw[->, line width=0.7pt] (0,0) -- (134,0);
  \node[font=\footnotesize, anchor=north east] at (134,-14) {$\bigl(\log(\text{Gram determinant})+2\cdot\text{index}\bigr)$ per dimension};
  \draw[line width=1.2pt, figdark] (34,-3) -- (34,17);
  \node[font=\footnotesize, text=figdark, align=center, anchor=south] at (34,18) {lower bound (Theorem C)\\ $\mathsf M-\text{errors}$};
  \fill[figlight] (34,2) rectangle (130,7);
  \node[font=\footnotesize, text=figdark, anchor=west] at (98,4.5) {integral families};
  \draw[densely dashed] (58,-3) -- (58,12);
  \node[font=\footnotesize, anchor=north] at (58,-3.5) {$\mathsf M$};
  \draw[black!60] (82,-3) -- (82,12);
  \node[font=\footnotesize, anchor=north, text=black!70] at (82,-3.5) {$\mathsf M+\text{errors}$};
  \draw[line width=1.2pt, figmid] (50,-3) -- (50,17);
  \node[font=\footnotesize, text=figmid, align=center, anchor=south] at (86,18) {upper bound (Theorems A, B)\\ $\mathsf M-m\cdot\mathrm{rem}+\text{errors}$};
  \draw[figmid, line width=0.5pt] (72,18) -- (51,14);
  \draw[->, figmid, line width=0.9pt] (82,10) -- node[above, font=\footnotesize] {$-\,m\cdot\mathrm{rem}$} (51,10);
  \draw[figmid!60, dashed, line width=1.1pt] (22,-3) -- (22,12);
  \node[text=figmid, font=\large] at (22,14.5) {$\times$};
  \node[font=\footnotesize, anchor=north, text=figmid, align=center] at (22,-3.5) {impossible\\ position};
\end{tikzpicture}
\caption{The sandwich behind the main inequality (schematic, not to scale). The axis shows the logarithm of the Gram determinant (the covolume), plus twice the index, per dimension. Theorem~C (blue) bounds it from below
by $\mathsf M$ minus errors; Theorems~A and~B (orange) produce a family for which it is at most $\mathsf M-m\cdot\mathrm{rem}$ plus errors. Thus, $\mathsf M$
drops out and $m\cdot\mathrm{rem}\le\text{errors}$ remains. The two bounds concern families of $n$ and of $D$ vectors; the comparison $n\le D$ is part of the proof (\crefrange{thm:A}{thm:C} and \cref{thm:star}).}
\label{fig:sandwich}
\end{figure}

The proof takes a few lines (\cref{fig:sandwich}), and three points in it carry the whole argument.

\emph{The main amount is never computed.} It is enormous, of size at least $x^4fa$, while the errors are of size $fa\log^5b$; but the same expression for it occurs in
both bounds, and the comparison of dimensions $n\le D$ allows it to be eliminated; of its value only the sign of $\mathsf M+F$ is used~\cite{Rubinstein2026outline}. What the two sides must share is not a numerical value but a formula.

\emph{The inequality is one-sided} because $\mathrm{rem}$ occurs on the upper side only. This matches \cref{sec:shape}, where an upper bound was all that was needed.

\emph{The remainder carries the factor $m$, and the errors carry no such factor.} This is the amplification of \cref{subsec:amplify}, and the reason for
lifting $m$ times.

\subsection{From the main inequality to the one-sided bound}\label{subsec:toonesided}
Solve the identity~\cref{eq:rem} for $R_{q_0}(x)$ and insert the main inequality, $f=\varphi(q_0)|\Phi_a|$ and $|\Phi_a|\le|\Phi_b|\log b$:
\begin{equation}\label{eq:threeterms}
R_{q_0}(x)\ \le\ \frac{\varphi(q_0)\log^6b}{m}+|R_{q_0}(x_1)|+\log b\cdot|R_1(x_1)| .
\end{equation}
The number of lifts satisfies $\sqrt x\le m\le2\sqrt x$, and $\log b\le2x^{\varepsilon}$; hence the first term is at most
$64\,\varphi(q_0)\,x^{-1/2+6\varepsilon}$. The other two are at most $x^{-2}$ and $2x^{\varepsilon-2}$ by the prime number theorem
(\cref{subsec:places}). Therefore, $R_{q_0}(x)\le(64\,\varphi(q_0)+3)\,x^{-1/2+6\varepsilon}$ for all sufficiently large $x\in\N$, where $\varepsilon$ is the parameter of the construction (which
requires $\varepsilon<\frac1{100}$). \cref{thm:onesided} for a given $\varepsilon$ follows by running the construction with a parameter
$\varepsilon'<\frac1{100}$, $7\varepsilon'\le\varepsilon$: the spare factor $x^{\varepsilon'}$ absorbs the constant for large $x$, and also the passage
to $x\in\R$, since $R(x)-R(\lfloor x\rfloor)\le26/x$ for $x\ge2$.

\emph{The exponent $\frac12$ enters in exactly one place: the division by $m\ge\sqrt x$.} With $m=1$ the bound~\cref{eq:threeterms} would be worse than
the trivial one. Why the proof can take $m$ as large as $\sqrt x$, and why it takes it no larger, is the subject of \cref{sec:tower}.

The errors, per dimension of $V$, are $F=f\,a\log^4b$ from the size of the short forms (\cref{thm:A}), $20\log(1+2b^2)\cdot f\,a\log^3b$ from the
index, counted twice (\cref{thm:A,thm:B}), and $3F$ from \cref{thm:C}; after division by $n\ge D/2$ they total at most $f\,a\log^5b$. The index is counted twice because a Gram determinant is sesquilinear: integrality is needed at $\iota$ and at its complex
conjugate~\cite[\S9]{Rubinstein2026outline}. The exact powers
of $\log b$ are irrelevant, since $\log b\approx x^{\varepsilon}$. What matters is the structure: every error is of the form $f\,a$ times a power of
$\log b$. None of them carries a factor $m$ or the rank $k$, although the main amount carries both. The number of places $f$ does depend on $m$, because the field $E$ does. But $\mathrm{rem}$ is, by~\cref{eq:rem} and up to the two terms at $x_1$,
the remainder $R_{q_0}(x)$ in the unit $a\,|\Phi_b|$, and $f\le\varphi(q_0)\,|\Phi_b|\log b$; hence dividing by $a\,|\Phi_b|$ leaves at most
$\varphi(q_0)\log^6b$ on the error side. No $m$ occurs in this bound, and so the bound for $R_{q_0}(x)$ improves like $1/m$.

\section{Primes and divisibility}\label{sec:inert}
\cref{thm:A} of \cref{sec:chebyshev} rests on two facts about the numbers that a theta lift produces. They are divisible by the primes that do not split in $K$ (the inert primes and the ramified prime $d$; we call them
\emph{non-split}), by an amount
given by the prime sums $s_{\mathrm{fin}}$ of~\cref{eq:sfin}. And their size is bounded by an expression $s_\infty$ in which the primes of that sum do not occur. This section
explains both facts and why setting one against the other is Chebyshev's comparison of \cref{subsec:integer}, with the scales separated. The numbers in
question are values at the origin of derivatives of products of theta functions of an elliptic curve with complex multiplication by $\mathcal O_K$.
The one-variable model is proved in full; the divisibility count in many variables and the size bound are stated and explained, not proved.

\subsection{A model in one variable}
We start with a model in one variable, taken from~\cite[\S5.1]{Eto2026v1}. Its point is the rate at which the derivatives become divisible. Let $p$ be a prime inert in $K$, let $W$ be the
completion of the maximal unramified extension of the ring $\Z_p$ of $p$-adic integers, and let $v$ be the valuation with $v(p)=1$. An elliptic curve with complex multiplication by
$\mathcal O_K$ has supersingular reduction at $p$~\cite{Deuring1941}. Its formal group is then a formal module of height one over $\Z_{p^2}$, the completion of
$\mathcal O_K$ at $p$, and over $W$ we may take it to have the logarithm $\ell(X)=\sum_{j\ge0}p^{-j}X^{p^{2j}}$~\cite{LubinTate1965},
\cite[Thm.~2, (5.2)]{Honda1970}. As a group over $\Z_p$ it has height two~\cite[\S6]{Rubinstein2026outline}. Write $\partial=\dd/\dd\ell$ for the invariant
derivative, $[z^a]F$ for the coefficient of $z^a$ in a power series $F$, and $\gamma_p=p/(p^2-1)=\sum_{e\in2\N-1}p^{-e}$. Here $W[[X]]$ is the ring of formal power series over $W$.
\begin{proposition}\label{prop:jet}
For $\theta\in W[[X]]$ and $a\in\N$,
\[
v\bigl(\partial^a\theta(0)\bigr)=v\bigl(a!\,[z^a]\,\theta(\ell^{-1}(z))\bigr)\ \ge\ v(a!)-\frac{a}{p^2-1}\ \ge\ \gamma_p\,a-\lfloor\log_pa\rfloor-1.
\]
\end{proposition}
\begin{proof}
Let $\varpi^{p^2-1}=p$. The series $\ell(\varpi Y)/\varpi=\sum_j\varpi^{p^{2j}-1}p^{-j}Y^{p^{2j}}$ has coefficients of valuation $(p^{2j}-1)/(p^2-1)-j\ge0$ and
linear term $Y$, so it and its inverse $\mu$ are integral. Since $\ell^{-1}(z)=\varpi\mu(z/\varpi)$, the series $\theta(\ell^{-1}(\varpi Y))$ is integral in $Y$,
and $v([z^a]\theta(\ell^{-1}(z)))\ge-a/(p^2-1)$. Legendre's formula $v(a!)=(a-\text{digit sum of }a)/(p-1)$, with the digit sum at most $(p-1)(\lfloor\log_pa\rfloor+1)$, and
$\frac1{p-1}-\frac1{p^2-1}=\gamma_p$ give the rest.
\end{proof}
The proof has three steps: rescale the variable by $\varpi$ until the function becomes integral; apply Legendre's formula to the factorial that a derivative of
order $a$ carries; pay $|\varpi|^a$ back. At a split prime the rescaling costs $a/(p-1)$ and nothing is left (\cref{subsec:divisibility}). The
development's count has the same three steps, in many variables.

\subsection{Many variables: odd powers and the cap}
A theta lift does not produce a jet of one integral function. It produces jets of products $g=\prod_r\theta(u_r^\dagger z)^{n_r}\cdot H$ of theta
functions of the CM curve, in variables $z_{\tau,i}$ indexed by the places $\tau\in\Phi$ and by $i$ in a finite set $\mathcal I$ of coordinates; the vectors $u_r$ form a tight frame
($\sum_rn_r(u_r^\dagger z)u_r=z$) integral at $p$, and $H$ is integral. Theta functions are not integral at $p$, and the question is what their denominators cost. The
development answers it by a normal form. For every prime $p$ that does not split in $K$ there are $\varpi$, with $v(\varpi)=1/(p^2-1)$ if $p$ is inert and $v(\varpi)=1/(2d-2)$ if $p=d$, and integral constants
$\lambda_{ej}$, independent of the frame, such that every such product satisfies
\begin{equation}\label{eq:normalform}
g(\varpi z)=U(z)\,\exp\Bigl(\frac{\varpi^{p+1}}{p}\sum_{e\in I_p}\sum_{j\in\N_0}\lambda_{ej}\,Q_e(z)^{p^j}\Bigr),\qquad
Q_e(z)=\sum_{\tau\in\Phi,\ i\in\mathcal I}z_{\tau,i}^{\,p^e}\,z_{-p^e\cdot\tau,\,i},
\end{equation}
with $U$ integral. Here, $I_p=2\N-1$ is the set of odd $e$ if $p$ is inert, and $I_d=\N_0$ for the ramified prime $d$. All the non-integrality sits in one exponential, and it couples each place $\tau$ only with its partners $-p^e\cdot\tau$: the
partners of~\cref{eq:sfin}.

\emph{Why odd powers.} The normal form comes from a congruence between embeddings: for $\alpha\in\mathcal O_E$ and $e\in I_p$,
\[
\tau(\alpha)^{p^e}\equiv\overline{(-p^e\cdot\tau)(\alpha)}\pmod{\pi_p},\qquad \pi_p=p\ (p\ \text{inert}),\quad \pi_d=\sqrt{-d}.
\]
On the cyclotomic part this is the familiar action of Frobenius, $\zeta\mapsto\zeta^{p^e}$; the minus sign and the complex conjugation must be matched on
$\sqrt{-d}$. There $(\sqrt{-d})^{p^e}\equiv\chi_K(p)^e\sqrt{-d}$, while complex conjugation gives $-\sqrt{-d}$. Hence, the congruence holds exactly when
$\chi_K(p^e)=-1$, that is, for odd $e$ at an inert prime; at $p=d$ both sides vanish modulo $\sqrt{-d}$ and every $e$ is allowed. In our reading the
complex conjugation is there because the form underlying the theta functions is Hermitian, so that a variable is paired with a conjugated one.
This is the origin of the weight $1-\chi_K$: the odd powers of an inert prime are exactly the $n=p^e$ with $1-\chi_K(n)=2$, and the powers of $d$ are
those with $1-\chi_K(n)=1$. The congruence is proved in~\cite[Lemma~6.1]{Rubinstein2026outline}.

\emph{The cap.} The exponential in~\cref{eq:normalform} has the coefficient $\varpi^{p+1}/p$ of valuation $\frac1{p-1}-1<0$ at an inert prime, and it is
what stands between $g$ and \cref{prop:jet}. Take a jet with $a$ derivatives in the variables at $\tau$. Without the coupling, the odd shift $e$
would contribute $a/p^e$ to the divisibility, as in the model. The coupling $Q_e$ ties these derivatives to the variables at the partner
$-p^e\cdot\tau$, which carries $\kappa(-p^e\cdot\tau)$ of them, and removing the denominators costs the smaller of the two numbers. What survives is a ramp:
\[
s_p(y,\sigma)=v(\pi_p)\sum_{e\in I_p,\ e\ge1}\Bigl(\frac y{p^e}-\kappa(-p^e\cdot\sigma)\Bigr)_+ ,\qquad v(\pi_p)=1\ (p\ \text{inert}),\quad v(\pi_d)=\tfrac12 .
\]
The development proves the count behind this, a lower bound for the valuation of every such jet by an explicit ``predicted divisibility'' (rate $\gamma_p$
times the number of derivatives, less one minimum per coupled pair, less a loss of logarithmic size). It applies the count to the shape of the jets
of the construction, adds it over the $m$ lifts, and obtains the divisibility
\[
\mathrm{gain}_p=m\Bigl(\sum_{\tau\in\Phi_a}s_p(a,\tau)+k\sum_{\sigma\in\Phi}s_p(\kappa(\sigma),\sigma)\Bigr),
\]
up to losses that go into the error $F$. Here $m$ is the number of lifts; the first sum comes from the long derivatives, of order $a$, at the places of
$\Phi_a$, the second from derivatives of order $\kappa(\sigma)$ at all places $\sigma$. (A few exceptional primes, and the places of $\Phi_a$ whose partner lies again in $\Phi_a$, are treated
separately; they cost errors only.) The explanation of the minimum by two ways of paying follows~\cite[\S12]{Rubinstein2026outline}. Finally $2\,v(\pi_p)\log p=\Lambda(p^e)(1-\chi_K(p^e))$ for $e\in I_p$ with $e\ge1$, in both cases, so
\[
s_{\mathrm{fin}}(y,\sigma)=\sum_{p\in\PP}2\,s_p(y,\sigma)\log p ,\qquad 2\sum_{p\in\PP}\mathrm{gain}_p\log p=m\sum_{\tau\in\Phi_a}s_{\mathrm{fin}}(a,\tau)+mk\sum_{\sigma\in\Phi}s_{\mathrm{fin}}(\kappa(\sigma),\sigma).
\]
Here $s_p=0$ and $\mathrm{gain}_p=0$ for the primes $p$ that split in $K$. The prime sum is the logarithm of a divisibility, prime by prime.

\subsection{Size and sharpness}\label{subsec:size}
The divisibility is compared with a size, and the size must be computable without knowing the primes that are being counted. A derivative of order $j$ costs
\[
s_\infty(j)=\log j!+j\log\varrho,\qquad \varrho=\frac{M_0}{\Omega},\qquad \Omega=e^{\gamma-\operatorname{Re}\frac{L'}{L}(1,\chi_K)}\,\frac{2\pi}{\mathrm{rd}_E},
\]
in logarithmic size, at every conjugate. Here $\gamma$ is Euler's constant, $\mathrm{rd}_E$ is the root discriminant of $E$, and $M_0$ is the principal level of
the construction, a product of two auxiliary primes. The bound is a Cauchy estimate. In our reading the norm is the Bargmann--Fock norm on Gaussians times polynomials, in which $\|z^j\|^2=j!$, so that a
derivative of order $j$ has squared size $j!$ times the $j$-th power of the squared scale of the Taylor variable. The inequality that the development proves
at the bottom is Cauchy's estimate for the exponential series, $r^j\le j!\,e^{jv+re^{-v}}$ for all $r,v>0$. The squared scale of the
variable is $\varrho=M_0/\Omega$: the factor $M_0$ comes from the level, and the rest, $\Omega^{-1}$, is the subject of the next paragraph. The main amount of \cref{sec:chebyshev} is the total size of the derivatives at all places, less their divisibility:
\[
\mathsf M=m\,k\sum_{\tau\in\Phi}\Bigl(s_\infty(\kappa(\tau))-s_{\mathrm{fin}}(\kappa(\tau),\tau)\Bigr).
\]
It is positive, indeed at least $x^4fa$. Unlike $s_\infty$ it contains the prime sums $s_{\mathrm{fin}}$, so it could not be evaluated without knowing
the primes; its value is never used (proof of \cref{thm:star}).

\emph{No individual prime of the sum enters the size $s_\infty$, but one constant in it must be exact.} The constant $\Omega$ is a definition. The content is a lemma: the scale of the Taylor
series, before the factor of the level, has squared modulus exactly $\Omega^{-1}$ at every conjugate over $K$. The proof is a quotient of two identities. One is algebraic: a certain number
has squared modulus $\mathrm{rd}_E/\sqrt d$ at every conjugate, by a computation of idelic norms, and this is the only place where the growing field $E$
enters. The other concerns the fixed field $K$ only: there is a number $u$, a unit at every finite place, such that the conjugates $\Lambda^\sigma$ of a CM lattice
satisfy
\[
\operatorname{area}(\Lambda^\sigma)\,|\sigma(u)|^2=\frac{2\pi^2}{\sqrt d}\,e^{\gamma-\operatorname{Re}\frac{L'}{L}(1,\chi_K)}\qquad\text{for all }\sigma\in\operatorname{Aut}(\C/K).
\]
It comes from Kronecker's first limit formula~\cite[Ch.~I, \S1]{Siegel1961} summed over the class group of $K$ (the development calls it the formula
of Lerch and of Chowla and Selberg~\cite{ChowlaSelberg1967}, in a form without $\Gamma$-values, and proves it by an elementary argument of the kind
in~\cite[Prop.~3.1]{Chamizo2022}); the unit $u$ comes from the integrality of isogenies.

Why exactness matters is seen by comparing the cost of one long derivative with the expected value $s_{\mathrm{main}}=a(\log a-w+c_1)$ of the prime sums,
where $w=\frac1f\sum_{\tau\in\Phi}\log\kappa(\tau)$ (\cref{subsec:places}). Since $c_1=-1-(\gamma-\operatorname{Re}\frac{L'}{L}(1,\chi_K))$, the definition of
$\Omega$ gives $\log\varrho=1+c_1+\log\frac{M_0\,\mathrm{rd}_E}{2\pi}$, and Stirling's formula gives
\[
s_\infty(a)-s_{\mathrm{main}}\le a\Bigl(w+\log\frac{M_0\,\mathrm{rd}_E}{2\pi}\Bigr)+1+\tfrac12\log a .
\]
The terms $a\log a$ match by Stirling, and the constant $c_1$, which carries $L'/L(1,\chi_K)$, cancels by the period identity. What is left is explicit
and algebraic, and it is paid by the choice of the level of \cref{sec:tower}. The constant cannot be absorbed there: the level is held from below by \cref{thm:A} and from
above by the second-moment computation of \cref{thm:B}, in which $c_1$ does not occur~\cite[\S12]{Rubinstein2026outline}. Suppose that the scale were larger than the mean value of the prime sums predicts, so that each long derivative cost $a\Delta$ more, with some $\Delta>0$ depending on $K$ alone.
Then the lower constraint on $\log N$ coming from \cref{thm:A} would rise by $m\Delta$, and by a short computation of ours it would leave the range allowed by \cref{thm:B} as soon as $m\Delta$ exceeds a fixed multiple of $\log b$, that is, for all large $x$.
Thus, an error in this direction could not be absorbed after the amplification. An error in the other direction would not obstruct these two constraints; we have not examined what else it would affect, and we do not claim that the two constraints alone force exact agreement. What the proof uses is that the period formula gives it.

At every conjugate the derivatives have the size $s_\infty$ predicted for their order, which knows about $K$ through one constant and about the
individual primes not at all; at every prime they are divisible by the actual prime sums $s_{\mathrm{fin}}$. This is Chebyshev's comparison of $\log n!$ with the
$v_p(n!)$, with the jet of a theta function in the place of $n!$~\cite[\S5]{Rubinstein2026outline},~\cite{Flamandzki2026}.
The prime number theorem is never used in it: the expected value $s_{\mathrm{main}}$ enters \cref{thm:A} only as a centering.

Here the two scales of \cref{subsec:divisibility} are separated in a precise sense. The ramps
vanish exactly for $\nu>x_1$, since every weight is at least $a/x_1$; thus only primes below $x_1$ take part, while the order of differentiation is
$a=x\,b$ with $b\ge x_1^{10^6}$. The valuations are real numbers, and the development rounds them only once, when it forms the rational normalizing
constant of \cref{sec:tower}, at a total cost of at most $b$ in the exponent, negligible against the error terms~\cite[\S5]{Rubinstein2026outline}.

The divisibility exponent is attained. For all orders $l_\tau$ with $\kappa(\tau)\le l_\tau\le\kappa(\tau)+x^{42}$, the development produces a non-zero
number $t_0$, with all conjugates at most $e^{fmb/k}$, such that at every prime $p$ some suitably normalized Taylor coefficient of order $(l_\tau)$ of a
product of theta data, divided by $t_0$, has valuation at most $\sum_{\sigma\in\Phi} s_p(\kappa(\sigma),\sigma)$: the values are not more divisible than predicted,
up to the controlled number $t_0$. This is not needed for the upper bound; it is what makes the main amount in \cref{thm:C} exact (\cref{sec:sha}). For one curve such
bounds, with equality for infinitely many indices, are known (Theorem~4.1 of the first arXiv version of~\cite{BannaiKobayashi2010}); the development
names them as related and does not use them.

\section{Amplification by theta lifts}\label{sec:tower}
\cref{sec:chebyshev} left two questions about \cref{thm:A,thm:B}: why the remainder enters \cref{thm:A} with the factor $m$, and why enough short integral
forms exist. This section answers both, and then explains why the proof takes $m\asymp\sqrt x$. The exponent $\frac12$
of the Riemann hypothesis is decided here: the proof balances a gain that is linear in $m$ against costs that grow quadratically in $m$.
The seesaw identity and the two hypotheses behind \cref{thm:B} are taken as inputs; the linear-algebra argument behind \cref{thm:B} is explained.

\subsection{The tower of theta lifts}\label{subsec:towertask}
To see the factor $m$ appear we need to know what $\Theta$ is. It is a composite of $m$ theta lifts. A theta lift is an integral
operator with a theta function as its kernel: it takes an automorphic form $\varphi$ on one unitary group to the form
$h\mapsto\int\varphi(g)\,\theta(g,h)\,\dd g$ on a larger one. The chain $\Theta$ runs through Hermitian spaces $Y_0\to Y_1\to\dots\to Y_m$ of ranks
$k+m-1+jt$, for fixed $k,t\in\N$; the first, which carries the target forms, is indefinite, and the last is definite. Lifts out of an
indefinite space are integrals over a symmetric space, not finite sums, and cannot be computed directly. Alongside there is a chain of definite spaces
$X_0\to\dots\to X_m$ of ranks $k+j(t+1)$, starting with the source forms; on a definite group automorphic forms are functions on finitely many
classes, and each lift is a finite sum over classes, weighted by the inverse orders of automorphism groups. The composite of the definite lifts,
restricted to a block of $X_m$ of one rank less (of the rank of $Y_m$), is the \emph{composite lift} of a source form (\cref{fig:tower}).

What makes the chain computable is that the two chains can be compared. A \emph{seesaw identity}, applied once at each lift, shows that
$\Theta(P\varphi)$ is a constant times the composite lift of $\varphi$, and so expresses it through values of derivatives of theta functions. These are derivatives of order $a$ at the
places of $\Phi_a$ and of order $\kappa(\tau)$ at every place $\tau$, and they are the values studied in \cref{sec:inert}. Each
lift brings the same derivatives, so each lift brings the same divisibility. The divisibility asked of the whole chain at a prime $p$ is the number $\mathrm{gain}_p$ of \cref{sec:inert}, and it carries the factor $m$.
The factor $m$ is literal: $m$ lifts, $m$ copies
of one prime sum. This is how the residue class sum of \cref{sec:shape} comes to be counted $m$ times.

\input{figures/figstyle}
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[fig, x=1mm, y=1mm, sp/.style={box, text width=31mm, minimum height=7mm, inner sep=2pt, font=\footnotesize}]
  \node[font=\small\bfseries] at (0,55) {definite chain};
  \node[font=\small\bfseries, align=center] at (64,55) {the chain $\Theta$ ($m$ lifts out of $V$)};
  \node[newish, sp] (X0) at (0,0)  {$X_0$, rank $k$\\ source forms $S$};
  \node[newish, sp] (X1) at (0,14) {$X_1$, rank $k+t+1$};
  \node[newish, sp] (Xm) at (0,46) {$X_m$, rank $k+m(t+1)$};
  \draw[solidrel] (X0) -- node[right, note] {lift: a finite sum over classes} (X1);
  \draw[solidrel, dotted] (X1) -- node[right, note] {$m$ lifts} (Xm);
  \node[box, sp] (Y0) at (64,0)  {$Y_0$, indefinite\\ target forms $V$};
  \node[box, sp] (Y1) at (64,14) {$Y_1$};
  \node[box, sp] (Ym) at (64,46) {$Y_m$, definite\\ rank $k+m(t+1)-1$};
  \draw[solidrel] (Y0) -- node[left, note] {lift} (Y1);
  \draw[solidrel, dotted] (Y1) -- node[left, note] {$m$ lifts} (Ym);
  \draw[solidrel] (X0) -- node[above, note] {$P_s$, $s\in\Gamma$} node[below, note] {Poincar\'e map} (Y0);
  \draw[solidrel] (Xm) -- node[above, note] {restriction to $Y_m$} node[below, note, text width=29mm] {level prime $N$, once: saves $a\log N$ per place of $\Phi_a$} (Ym);
  \node[note, text width=27mm] at (32,22) {\emph{seesaw identity}, one lift at a time: $\Theta(P\varphi)$ is a constant times the composite lift of $\varphi$};
  \draw[decorate, decoration={brace, amplitude=5pt, mirror}, line width=0.7pt] (-19,-4) -- (-19,50)
    node[midway, left=7pt, note, align=right] {at each lift:\\ the same derivatives,\\ the same divisibility;\\ the gain is counted\\ $m$ times};
  \draw[unchecked, -] (85,-4) -- (85,50);
  \node[note, text=figmid, align=left, text width=19mm, anchor=west] at (86.5,23) {\raggedright twisted lifts $\Theta_\xi$, one twist $\xi$ per prime $\ell$: used in Theorem~C};
\end{tikzpicture}
\caption{The tower of theta lifts (schematic; only the ranks are as in the development). The chain $\Theta$ of $m$ lifts out of the target
forms cannot be computed directly, because $Y_0$ is indefinite; the seesaw identity expresses $\Theta(P\varphi)$ through the definite chain, whose lifts are
finite sums and whose values are values of derivatives of theta functions (\cref{sec:inert}). Orange: the twisted lifts $\Theta_\xi$ that Theorem~C uses to read
valuations (\cref{subsec:act4idea}).}
\label{fig:tower}
\end{figure}

\subsection{How Theorem A is assembled}\label{subsec:assembly}
\cref{thm:A} compares two things: how large a lifted form is at the complex places, and how divisible it is at the primes. Its size bound
is not an assumption about primes; it is an identity, together with three estimates. Recall from \cref{subsec:size} the
Cauchy bound $s_\infty(j)=\log j!+j\log\varrho$ on a $j$-th derivative, with the scale $\varrho$ fixed exactly by a period formula.

\emph{Size.} The composite lift of a short form is at most $m\bigl(|\Phi_a|\,s_\infty(a)+k\sum_{\tau\in\Phi} s_\infty(\kappa(\tau))\bigr)$
in logarithmic size at every conjugate, up to errors. The restriction at the end saves $|\Phi_a|\,a\log N$, where $N$ is the level prime
(\cref{subsec:ledger}). No prime below $x$ occurs in this bound.

\emph{Divisibility.} At each non-split $p<x_1$ the lift is divisible by $p^{\mathrm{gain}_p-\mathrm{err}_p}$, where the losses
satisfy $\sum_p\mathrm{err}_p\log p\le f\,a\log^3b$.

\emph{Normalization.} Multiply by the rational number $c_B=\prod_pp^{-\lfloor\mathrm{gain}_p-\mathrm{err}_p\rfloor}$, the product over
the non-split $p<x_1$ and the level prime $N$. Integrality is kept, by the divisibility. Because $c_B$ is rational, it has the same absolute value at
every conjugate, and it divides the size by $\exp(2\sum_{p\in\PP}\mathrm{gain}_p\log p)$ up to the losses and the rounding. The rounding happens once, at
each prime, when $c_B$ is formed, and it costs at most $2b$ in total (on the squared norm).

The identity that rewrites the result is
\[
\mathsf M-m\cdot\mathrm{rem}+2\sum_{p\in\PP}\mathrm{gain}_p\log p\;=\;m\,|\Phi_a|\,s_{\mathrm{main}}+m\,k\sum_{\tau\in\Phi} s_\infty(\kappa(\tau)).
\]
It is purely algebraic: it is the definitions of $\mathsf M$ and $\mathrm{rem}$ unwound. The gains cancel exactly against the
normalizing constant. The size $s_\infty(a)$ is replaced by its expected value $s_{\mathrm{main}}$, and their difference is paid by the
level: by the choice of $N$, $m\bigl(s_\infty(a)-s_{\mathrm{main}}\bigr)-a\log N\le32\,a\log b$ at each place of $\Phi_a$. (The constant of
the mean has already cancelled exactly between $\varrho$ and $s_{\mathrm{main}}$; the level absorbs only explicit quantities.) What is left is
$\mathsf M-m\cdot\mathrm{rem}$, plus errors of size at most $F=f\,a\log^4b$: after division, a positive remainder makes a lifted form
shorter than expected, $m$ times over.

\cref{thm:A} does not assert that the lifts are non-zero; non-vanishing is supplied by \cref{thm:C} (\cref{subsec:act4idea};~\cite[\S8]{Rubinstein2026outline}). The index part of \cref{thm:A} comes from the same divisibility. At each prime the forms whose lift is as divisible as predicted form a
submodule, whose colength is at most $\mathrm{err}_p$ times the dimension of the source. Since $\sum\mathrm{err}_p\log p\le f\,a\log^3b$,
this gives the index bound of \cref{thm:A}.

\subsection{Theorem B and the second-moment argument}\label{subsec:secondmoment}
\cref{thm:B} says that the images of few translates $P_s$, $s\in\Gamma$, span almost all of $V$. It is the one place where linear algebra
does the work. In frame language (compare Welch's bound~\cite{Welch1974}) it is a statement about an almost tight frame; the development cites
Welch for rank bounds from second moments and Wolsey~\cite{Wolsey1982} for the greedy covering. The finite group $\Gamma$ acts unitarily, and $P_s=sP$ for one map $P:S\to V$ (which includes a projection commuting with
$\Gamma$). Write
$\|\cdot\|$ for the Hilbert--Schmidt norm and $D_S=\dim S$. Two hypotheses are made, with a small $\eta$.
\begin{itemize}
\item[(H1)] \emph{Near-isometry in mean square:} $\|P\,\mathrm{pr}_U\|^2\ge\dim U-\eta D_S$ for every subspace $U\subset S$.
\item[(H2)] \emph{Second moment:} $D\sum_{s\in\Gamma}\|P^*sP\|^2\le(1+\eta)\,|\Gamma|\,D_S^2$.
\end{itemize}
For orientation: $\sum_ssPP^*s^{-1}$ has trace about $|\Gamma|D_S$ on the $D$-dimensional space $V$, so Cauchy--Schwarz gives
$D\sum_s\|P^*sP\|^2\ge|\Gamma|\,D_S^2$, up to the error in (H1). Hypothesis~(H2) says that the second moment of the operators is nearly as
small as Cauchy--Schwarz allows. In frame language, the vectors $sPe_i$ come close to equality in the Welch bound, so they nearly form a
tight frame.

The argument has three steps. For a subspace $W\subset V$ with $\dim W=\alpha D$, the same Cauchy--Schwarz gives
$\bigl(\sum_s\|\mathrm{pr}_WsP\|^2\bigr)^2\le\dim W\cdot|\Gamma|\sum_s\|P^*sP\|^2$. Hence, by (H2), some $s$ has
$\|\mathrm{pr}_WsP\|^2\le\frac{1+\alpha+\eta}2D_S$. By (H1), the preimage of $W$ under that translate then has dimension at most about
$\frac{1+\alpha}2D_S$, so $sP$ adds many new directions to $W$. Adding such translates greedily, the missing codimension falls
geometrically. After $O(\frac D{D_S}\log\frac1\eta)$ steps, all but a fraction $O(\eta)$ of $V$ is spanned. With
$\eta\approx b^{-2}$ this gives the statement of \cref{thm:B}, up to its explicit constants, which we do not derive~\cite[\S13]{Rubinstein2026outline},~\cite{Flamandzki2026}.

The linear algebra is elementary. The arithmetic is in the two hypotheses. (H2) comes from unfolding the inner products of Poincaré
series, $\langle sP e,Pe'\rangle$, into sums over rational points, of Kloosterman type. The leading contribution is bounded above by Siegel's formula,
and the dimension $D$ is compared with the source by a trace formula. We read these at the level of statements.

\subsection{The balance between gain and cost}\label{subsec:ledger}
In the main inequality only the remainder carries the factor $m$. If nothing else
happened, a longer tower would always be better. Something else happens: in our reading of the comparisons, \emph{the cost of one lift
grows in proportion to $m$}. The lower bound, \cref{thm:C}, is assembled from the $m$ single lifts. Its total allowance is $F$, so each lift may
cost at most $F/m$. If one lift costs about $f\,m\,b$ times a power of $\log b$, then $m$ lifts cost $f\,m^2b$ times that power. The budget is
$F=f\,x\,b\log^4b$. Therefore,
\[
m^2\ \lesssim\ x\cdot(\text{a power of }\log b),
\]
while the one-sided bound~\cref{eq:threeterms} improves like $1/m$. The development does not carry a term $m/x$: it fixes $m\le2\sqrt x$, so
that the cost fits inside the budget. Heuristically, if $m$ were left free and the cost kept as a term, one would expect the form $R\lesssim\frac1m+\frac mx$ of
\cref{subsec:amplify}, smallest at $m\approx\sqrt x$ (\cref{fig:sqrt}); this is a conceptual model, not a proved inequality. Rubinstein, who lists three costs quadratic in $m$, writes that $\frac12$ is
``where the linear gain in $m$ meets the quadratic cost''~\cite[\S10]{Rubinstein2026outline}; see also~\cite{Flamandzki2026}.

Several comparisons in the development force $m^2\lesssim x$ up to powers of $\log b$: one in \cref{thm:A} (the loss at the level prime) and three in
\cref{thm:C}, of which one is only apparent. Only for one of them, the cost of a comparison operator in \cref{thm:C}, could we confirm with the actual amounts,
and not only with the formulas as written, that the factor $m$ is real. We have not determined which comparison is essential, and our search was
not exhaustive. Thus, the bookkeeping of this proof requires $m\asymp\sqrt x$, with some powers of $\log b$ to
spare. Our reading does not show that no variant of the construction could afford a longer tower.

\emph{The level prime.} $N$ is a prime chosen with $\log N$ in a window of width $\sqrt{\log b}$ above a target value, of which $m$ copies
of the per-lift constant make up the main part; hence $m\log b\le\log N\le30\,m\log b$. Its logarithm is proportional to $m$ because $N$
absorbs, once, the $m$ copies of $s_\infty(a)-s_{\mathrm{main}}$ in \cref{thm:A}. It is pinned from below by \cref{thm:A} and from above by
\cref{thm:B}, where the number of source forms grows with $N$~\cite[\S12]{Rubinstein2026outline}.

A literal Stepanov count (\cref{subsec:amplify}) also occurs in the shortened proof: a polynomial vanishing to a given order at all $q$ residue
classes has degree at least $q$ times that order. It is used inside \cref{thm:A}, in a lemma on the elementary divisors of Hecke operators at the
exceptional primes, and not as the mechanism that produces $\sqrt x$ (Flamandzki~\cite{Flamandzki2026} points out the same count in the compact
edition).

\section{The lower bound and denominator control}\label{sec:sha}
\cref{thm:C}, the lower bound of the main inequality, is Liouville's inequality (\cref{lem:liouville}) applied to one well-chosen number.
It needs an exact formula for the size of that number, which gives the main amount $\mathsf M$, and control of its denominators, which are
the cost of \cref{subsec:paying}. This section shows that the cost falls entirely on the error side. The inner product formulas, Ribet's method and the bounds for Selmer groups are taken as inputs; we describe what each supplies.

\subsection{Reduction of Theorem C to a height bound}\label{subsec:act4idea}
For a character $\xi$ as below let $\Theta_\xi$ be the lift twisted by $\xi$, and put $Z(\xi)=\det(\Theta_\xi^*\Theta_\xi)$ on $V$. Complete the family
$y_1,\dots,y_n$ of \cref{thm:C} to a basis of $V$ by at most $(4/b^2)D$ \emph{auxiliary forms}; they cost at most $(D-n)(2x_1^2b^2+b)$, far below
$Db$, which is why \cref{thm:B} must fill all but a proportion $4/b^2$ of $V$. The Gram determinant $\operatorname{Gram}_1$ of the untwisted lifts of the
basis is $Z(1)$ times that of the basis. Its size at every conjugate is bounded by the covolume; its valuation at an embedding $\iota$ above $\ell$ is read
through a twisted copy:
\[
\operatorname{Gram}_1=\operatorname{Gram}_{\xi_\iota}\cdot\frac{Z(1)}{Z(\xi_\iota)}\qquad(\text{up to a controlled scalar}),
\]
where $\operatorname{Gram}_{\xi_\iota}$ is integral at $\iota$ up to $2\delta_\ell$ from the index. Therefore, Liouville's inequality, applied to the single
non-zero number $\operatorname{Gram}_1$, reduces \cref{thm:C} to a bound for the height (\cref{subsec:height}) of the family $\iota\mapsto Z(1)/Z(\xi_\iota)$:
\[
\operatorname{ht}\bigl(Z(1)/Z(\xi_\iota)\bigr)\ \le\ D\,(b+F-\mathsf M).
\]
The lifts are injective, and thus $Z(\xi)\ne0$. This is where non-vanishing lives; \cref{thm:A} never claims that a lift is non-zero
(\cref{subsec:assembly}).

The twist may change with the prime, because a height measures each $\iota$ only at its own prime $\ell$: $\xi_\iota$ is chosen with conductor prime
to $\ell$, so that the powers of the norm of the conductor in the formulas are units at $\iota$ and cost nothing there. The number
$\operatorname{Gram}_1$ stays fixed; only the auxiliary twisted determinant changes with the place (in the development's words: sizes are read
untwisted, valuations twisted)~\cite[\S8]{Rubinstein2026outline},~\cite{Flamandzki2026}.

\subsection{The exact formula and the main amount}\label{subsec:exactsize}
The height bound contains $-D\mathsf M$ exactly, because the Gram form of a lift is a constant times a Hecke operator. For the chain: on the target
forms, $\Theta_\xi^*\Theta_\xi$ is a scalar times a product of $m$ Hecke operators, and the modulus of the scalar is a product of ratios of $L$-values.
Each single lift has the same shape, and its Hecke operator has the same determinant on the target forms as on its source,
because each Hecke eigensystem occurs with the same multiplicity in both. Hence, these operators cancel, and
\[
\frac{Z(\xi)}{Z(1)}=\mathcal C(\xi)^D\prod_{j=1}^m\frac{Z_j(\xi^j)}{Z_j(1)} ,
\]
where $Z_j$ is the determinant for the $j$-th single lift and $|\mathcal C(\xi)|$ is an explicit product of $L$-value ratios and of a power of the norm
of the conductor. For an analyst: $\Theta^*\Theta$ is a known operator up to one constant, as for a tight frame, where it is a multiple of the identity.
Rallis's inner product formula~\cite{Rallis1987} is used only for part of this (single lifts into much larger groups, including lifts of characters of
$U(1)$, and an equal-rank form for a character). Most of the $m$-fold chain lies outside its range, and there the development proves the identity itself,
with exchange identities of Siegel--Weil type (for a related form see~\cite[Thm.~1.3]{GanQiuTakeda2014}).

\emph{The two parts of the main amount.} In each single-lift ratio a comparison operator moves the twist into a single number, a ratio of products of
partial $L$-values at integers of anticyclotomic Hecke characters of $E$, not of Dirichlet characters. The main amount appears as the height of the
inverse of this ratio, over $k/2$ principal pairs for each of the $m$ lifts. Its size part comes from an exact formula: by Rallis's formula for the lift of
a character of $U(1)$, the squared norm of the untwisted lift is a constant times factorials, powers of the period and one $L$-value, which lies where its
Euler product converges and changes the logarithm by at most $4f$; what is left is $\sum_{\tau\in\Phi} s_\infty(\kappa(\tau))$. Its divisibility part comes from
the sharpness of \cref{sec:inert}: the twisted side is not divisible by more than the prime sums allow, which contributes $-\sum_{\tau\in\Phi} s_{\mathrm{fin}}(\kappa(\tau),\tau)$.
This is the two-way reading of \cref{subsec:oneineq}: upper and lower estimates close at the same exponent.

\subsection{Denominators and twists}\label{subsec:denominators}
What remains is the cost: the denominators of the $\Z^2$ example of \cref{subsec:paying}. The proof projects integral forms onto the space of lifts, but
only forms orthogonal to the \emph{false lifts}, forms that satisfy the same Hecke equations as the lifts without being lifts. On such forms the projection
does not increase the norm at any conjugate, but it need not preserve integrality. Per lift, the total over all $\ell$ of the $\ell$-adic size of the
denominators is at most $f\,a\log^3b/(m\,k)$; over the chain this contributes at most $8Dfa\log^3b$ to \cref{thm:C}, a factor $\log b/8$ below the
allowance $DF$.

Ribet's method~\cite{Ribet1976} turns a denominator into a class in a \emph{Selmer group} (Galois cohomology classes with prescribed behavior at
each prime) of the Galois representation attached to the twisted lift. The development bounds the length of that class by three parts: (i) a local loss
above $\ell$; (ii) a twisted Selmer group; (iii) cohomology groups of the \emph{Tate twists} $\mathcal O(-e)$, $0\le e<t$, with $t$ as in \cref{sec:tower}, that is,
of the coefficient ring on which Galois acts through the $(-e)$-th power of the cyclotomic character. For~(ii) the proof does not bound the Selmer group
that arises; it changes it. For each $\ell$ it chooses an anticyclotomic character of $\ell$-power order, ramified at new auxiliary primes and trivial
above $\ell$, for which the twisted Selmer groups of its first $m$ powers are all short, of length bounded by a quantity fixed by the level.
The bound involves neither the size of the original Selmer group nor any class number.

\subsection{Odd and even classes}\label{subsec:oddeven}
The groups in (iii) are what is left. Complex conjugation $\mathbf c$ splits a cocycle $z$ into an even part $z+z\circ\mathbf c$ and an odd part
$z\circ\mathbf c-z$, and the two parts are handled in opposite ways.

\emph{Odd classes: one integer for all primes.} One integer $X$, of which the class number $h_E$ of $E$ is a factor and whose logarithm is a polynomial in
$x$, bounds the length of the odd classes at every prime $\ell$, $2$ included, for every coefficient ring with enough roots of unity, every level
and every $e<t$. For $e\ge1$ the odd components are killed by Stickelberger-type elements at the negative integer $-e$ (the only analytic input is
$L(\chi,-e)\ne0$ when the parities match), and the classes are then detected at few points: for large $\ell$ by Kolyvagin's Euler system of Gauss sums
(a compatible family of cohomology classes over a tower of fields), for small $\ell$ by a crude count in ray class groups. The development cites
Coates--Sinnott~\cite{CoatesSinnott1974}, Rubin's \emph{Euler Systems}~\cite{Rubin2000} and Rubin's account of Kolyvagin's system of Gauss
sums~\cite{Rubin1991}; see also~\cite{Kolyvagin1990}. The Iwasawa main conjecture is not used by the development; this is a statement about the dependencies of the implementation, not about mathematical necessity. What matters about $X$ is its uniformity: one finite
bound valid for all $\ell$ and all levels is needed, since for $e\ge1$ the cocycles see the class groups of the fields generated over $E$ by $\ell$-power
roots of unity, which $h_E$ alone does not control (our reading).

\emph{Even classes: no direct quantitative bound.} Vandiver's conjecture lives in the even classes, and the proof does not bound their size directly. It chooses auxiliary places
of Taylor--Wiles type~\cite{TaylorWiles1995} one after another, each with a Frobenius prescribed by Chebotarev's theorem and with a new \emph{Kummer map}:
a homomorphism on a Galois group, coming from a global relation over the maximal real subfield $E^+$ of $E$, which satisfies a reciprocity law over the
chosen places. Each new map vanishes at the earlier places, so only one term of the reciprocity law survives, and the even class is killed at the new
place up to small torsion; enough Kummer maps exist by a Greenberg--Wiles-type count~\cite[Thms.~2.18--2.19]{DarmonDiamondTaylor1995}. Hence,
$z\mapsto z\circ\mathbf c-z$ embeds the relevant cocycles into the odd classes, modulo torsion bounded by the level and trivial for large $\ell$. About the
even classes only their finiteness is used, and the number of points that detect them, a polynomial independent of the size of any class group.

\emph{What is charged.} The correct statement is not ``the even part does not appear''. It is that no quantitative bound for the even part is
needed. The full class number $h_E$, plus part included, does enter: it is needed for the component $e=0$, which has no parity condition and consists of
all everywhere unramified homomorphisms, and as a factor of $X$ it is charged for every $\ell$ and every $e$. It enters only through a crude Minkowski-type
bound, $\log h_E\le x^{30}$, negligible against the budget~\cite[\S14]{Rubinstein2026outline}. The largest term of the budget is not the odd part but a
local loss above $\ell$, coming from $p$-adic Hodge theory; in our reading it is one of the candidates for the upper constraint on $m$
(compare~\cite[\S14]{Rubinstein2026outline}). All other terms are polynomial in $x$ or have logarithm at most $x^{30}$, while the
allowance contains the factor $b=e^{x^\varepsilon}$.

\emph{The heavy theories.} This step uses the deepest inputs of the proof: Galois representations attached to automorphic forms on unitary groups,
constructed in the development through Shimura varieties in a weaker form that suffices (compatibility of Frobenius with Hecke polynomials at most
primes~\cite[\S14, p.~41]{Rubinstein2026outline}; compare~\cite{ChenevierHarris2013}); $p$-adic Hodge theory; Chebotarev's density theorem; and a
Greenberg--Wiles-type count. They enter only the error side of \cref{thm:C}, never the main amount. For a detailed outline of the proof of \cref{thm:C} see~\cite[\S14, pp.~40--41]{Rubinstein2026outline}.

\section*{Use of AI tools}
The reading of the Lean development, the literature searches and the drafting of this paper were carried out with AI agents: Anthropic's Claude
(Fable~5.2 and Opus~5.5), running in Claude Code.
Building the readable edition of the Lean codes,
the listing of axioms and the extraction of dependencies were run on the author's machine.
An audit comparing the original development with the shortened proof,
made by reading the two sources and their import structure,
was prepared with OpenAI's Codex.
We used it as a list of claims to examine; the claims on which this paper relies were derived again
from the source by the agents above, and the audit is not counted here as a verification. ChatGPT was used for critical reading of drafts and for editorial
advice. It did not examine the Lean source, and it verified none of the mathematics.
Bibliographic data were taken only from sources that the agents retrieved; pinpoints are given only where the statement was compared with the source.
The human author directed the work, chose its scope and presentation, read and revised the whole manuscript, and is responsible for the content; he did not verify the Lean source independently of the agents. Errors may remain, and corrections
are welcome.

\appendix
\section{Classical inputs}\label{app:classical}
The table lists results from the literature that the argument uses, in the form used, and a few that the Lean files name as related (``cited by the
development''). A pinpoint is given only where we compared it with the source.

\begin{small}
\begin{longtable}{>{\raggedright}p{0.36\linewidth}>{\raggedright}p{0.34\linewidth}>{\raggedright\arraybackslash}p{0.21\linewidth}}
\toprule
statement & reference & form used\\
\midrule
\endhead
one-sided bound $\Rightarrow$ zero-free half-plane & Landau~\cite{Landau1905}; \cite[Lemma~15.1]{MontgomeryVaughan2007}; \cite[Ch.~II, Thm.~5b]{Widder1941} & positive measures\\
zero-density for quadratic twists & Jutila~\cite[Thm.~2]{Jutila1975}; Heath-Brown~\cite[Thm.~3]{HeathBrown1995} & a much weaker form, proved from P\'olya--Vinogradov\\
primes in a residue class & Dirichlet (Mathlib) & divergence of $\sum\log p/p$\\
prime number theorem in progressions & classical & fixed modulus, any power of $\log$\\
product formula for a determinant (size against divisibility) & Bost~\cite{Bost2001} (related; cited by the development) & Gram determinants; no slopes\\
good reduction of CM curves; supersingularity at inert primes & Serre--Tate~\cite{SerreTate1968}; Deuring~\cite{Deuring1941} & classical form\\
height-two Lubin--Tate groups & Lubin--Tate~\cite{LubinTate1965}; Honda~\cite[Thm.~2, (5.2)]{Honda1970} & explicit logarithm\\
divisibility of Taylor coefficients of sigma functions at supersingular primes & Bannai--Kobayashi~\cite{BannaiKobayashi2010} (related; cited by the development) & lower bound and sharpness\\
Kronecker's limit formula; formula of Lerch, Chowla--Selberg & \cite{ChowlaSelberg1967,Siegel1961,Chamizo2022} & sum over the class group of $K$; no $\Gamma$-values\\
theta correspondence, seesaw, inner product formula & Rallis~\cite{Rallis1987}; \cite{GanQiuTakeda2014} (related) & in part; most of the chain is treated directly\\
rank bounds from second moments; greedy covering & Welch~\cite{Welch1974}; Wolsey~\cite{Wolsey1982} (cited by the development) & \cref{thm:B}\\
dense sets without short relations & Behrend~\cite{Behrend1946}; Shapira~\cite{Shapira2006} & choice of the places $\Phi_b$\\
denominators and Selmer classes & Ribet~\cite{Ribet1976} & \cref{sec:sha}\\
annihilation of odd classes; Euler system of Gauss sums & Coates--Sinnott~\cite{CoatesSinnott1974}; Rubin~\cite{Rubin1991,Rubin2000} (cited by the development); Kolyvagin~\cite{Kolyvagin1990} & uniform in $\ell$, finite level\\
main conjecture of Iwasawa theory & Mazur--Wiles~\cite{MazurWiles1984} & not used by the development\\
Galois representations of automorphic forms on unitary groups & Chenevier--Harris~\cite{ChenevierHarris2013} (cited by the development) & weak form, proved in the development\\
class number bound & Minkowski (Mathlib) & $\log h_E\le x^{30}$\\
\bottomrule
\end{longtable}
\end{small}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\providecommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}